\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor,tikz}
\usepackage{hyperref}
\definecolor{darkblue}{rgb}{0,0,.7}
\definecolor{darkred}{rgb}{.68,0,0}
\definecolor{darkgreen}{rgb}{0,.28,0}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,
 urlcolor=darkblue,pdfauthor={Igor Pak},pdftitle={Counting triangulations of planar point sets is sharp-P-complete}}
\newcommand{\defn}[1]{\emph{\color{darkblue}#1}}
\newcommand{\defng}[1]{\emph{\color{darkgreen}#1}}
\def\.{\hskip.06cm\relax}
\def\ts{\hskip.03cm\relax}
\def\nin{\noindent}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\numberwithin{figure}{section}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\shp}{\#\mathrm P}
\title[Counting triangulations of planar point sets]{Counting triangulations of planar point sets\\ is $\shp$-complete}
\author{Igor Pak}
\date{}
\begin{document}
\begin{abstract}
Counting full triangulations of a planar point set is \ts $\shp$-complete
under polynomial-time Turing reductions, even for integer points
in general position.  The same holds when interior points may be
omitted.  We modify Eppstein's construction
for polygons with holes and remove the prescribed boundary edges
one matching at a time.  We interpolate by moving a diagonal
past an interior point.  For the second result we estimate how often
three prescribed edges occur together after projection.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The problem}
How many ways are there to triangulate a given set of points in the plane?
If the points are in convex position, the answer depends only on their
number and is given by a Catalan number.  With just one interior point,
the answer can already depend on its position relative to the diagonals.
In this paper we use precisely this dependence to prove hardness in
the general case.

Let \. $P\subset\mathbb Q^2$ \. be a set of \ts $n\ge3$ \ts points in
\defn{general position}, i.e., no three points are collinear.
A \defn{full triangulation} of \ts $P$ \ts is a subdivision of its convex hull
into triangles meeting along common faces, with vertex set \ts $P$.
We write \ts $t(P)$ \ts for the number of full triangulations and
\ts $\partial P$ \ts for the set of vertices of the convex hull of \ts $P$.
The coordinates are given in binary.  We use the counting class
\ts $\shp$ \ts of Valiant~\cite{Val79} and polynomial-time Turing reductions,
in which the algorithm may make polynomially many exact counting
queries.

\smallskip
\begin{thm}\label{th:main}
Computing \ts $t(P)$ \ts is \ts $\shp$-complete under polynomial-time Turing
reductions.  This holds also for integer coordinates.
\end{thm}
\smallskip

Eppstein~\cite[$\S$5]{Epp20} asked for the complexity of computing
\ts $t(P)$.  De~Loera, Rambau and Santos~\cite[Exercise~8.16]{DRS10}
asked the corresponding question when interior points may be
omitted.  In their convention the number of triangulations of
\ts $P$ \ts is
\[
         t_*(P)\ :=\ \sum_{\partial P\subseteq S\subseteq P} t(S) \ts.
\]

\smallskip
\begin{cor}\label{c:all}
Computing \ts $t_*(P)$ \ts is \ts $\shp$-complete under polynomial-time
Turing reductions, even for integer points in general position.
\end{cor}
\smallskip

We prove the corollary in~$\S$\ref{s:all}.  Until then all triangulations are full.

\smallskip

\subsection{The idea of the proof}
For a set \ts $F$ \ts of pairwise noncrossing segments with endpoints in \ts $P$,
write \ts $t(P;F)$ \ts for the number of triangulations containing \ts $F$.
Eppstein~\cite{Epp20} proved hardness for polygons with holes.
If we prescribe the boundary edges of such a polygon, we can count
triangulations independently on the two sides of the boundary.
The difficulty is to dispense with these prescriptions.

We first arrange that the prescribed edges form a graph of maximum
degree two and fall into a bounded number of matchings of parallel
edges.
We then show how to remove one matching \ts $H$ \ts while keeping the
requirements on the remaining edges \ts $F$.  Here and below, removing
a requirement allows the edge to be either present or absent.
The oracle answers then determine \. $t(P;F\cup H)$\ts.

Imagine that the edges of \ts $H$ \ts are horizontal, at distinct heights.  Replace their
endpoints by very short, nearly horizontal chains.  Tilt the two
chains at opposite ends of an edge towards one another, so that
their upper sides face each other.  At different heights an upper
side faces a lower side.  If each of the two facing paths has
\ts $m$ \ts edges, the strip between them can be triangulated in
\. $\binom{2m}{m}$ \. ways.  We use this large factor to detect the
simultaneous presence of all edges of \ts $H$.

There are two obstacles.  First, prescribing a long upper path
also changes the lower path.  We separate these effects by moving
a diagonal past an interior point.  Diagonals of equal span give
the same change in the number of triangulations of the small point
set taken by itself.  They give \emph{different} changes when the
set is viewed from outside.  This gives the interpolation we need.

Second, two triangulations containing all the prescribed edges can
have very different numbers of extensions.  We cut the paths at the
prescribed contacts and use another interpolation to give a piece
of length \ts $i$ \ts weight \ts $2^{-i-1}$.  If the piece can distribute its
edges among \ts $d$ \ts neighbors, its total contribution is
\begin{equation}\label{e:geom}
       \sum_{i\ge0} \. 2^{-i-1}\binom{i+d-1}{i}
             \ = \ 2^{d-1} \,.
\end{equation}
Thus each incidence gives a factor of two, with one factor of two
removed for each piece.  Euler's formula makes the product the same
for every triangulation.  Only finitely many moments of these
weights enter the computation.

\smallskip

\subsection{Structure of the paper}
We review the literature in~$\S$\ref{s:hist}.  In~$\S$\ref{s:geometry}
we construct the restricted family of polygons.  In~$\S$\ref{s:projection}
we count triangulations after replacing several points at once,
and in~$\S$\ref{s:affine} we give the diagonal interpolation.
We state the reduction for a single matching in~$\S$\ref{s:match}.
Sections~\ref{s:binomial}--\ref{s:equal} complete the proof of Theorem~\ref{th:main}.
The proof of Corollary~\ref{c:all} is in~$\S$\ref{s:all}.

\medskip

\section{Historical remarks and related work}\label{s:hist}

\subsection{Which triangulations?}
De~Loera, Rambau and Santos~\cite[Chs.~3 and~8]{DRS10} give
several reasons why the planar problem deserves separate attention.
Full triangulations in the plane are the maximal
noncrossing sets of edges~\cite[Lemma~3.1.2]{DRS10}.  They all have
the same number of edges.  Moreover, any two can be connected by
diagonal flips, going back to Lawson~\cite{Law72}.  These facts
make it easy to find a triangulation and possible to list them
without repetitions.  In higher dimensions even the number of simplices
can vary from one triangulation to another.

There is also a classical enumeration of \emph{rooted planar maps}
with triangular faces, due to Tutte~\cite{Tut62}, see also
\cite[Thm.~3.3.5]{DRS10}.  Here the embedding is considered up to
homeomorphism.  In our problem the points are fixed and the edges
are straight.  Even four points illustrate the difference between
geometry and abstract enumeration.  There are two triangulations
of a quadrilateral and only one of a triangle with an interior point.
For larger sets, the signs of the oriented triples, called the
\defn{order type}, determine all crossings and hence \ts $t(P)$.

\smallskip

\subsection{How large can the answer be?}
For \ts $n$ \ts points in convex position we have \ts $t(P)=C_{n-2}$,
where \ts $C_j=\frac{1}{j+1}\binom{2j}{j}$ \ts is the \ts $j$-th Catalan
number.  Two classical examples on \ts $2k$ \ts points illustrate the
range of \ts $t(P)$, see~\cite[$\S$3.3.1]{DRS10}.  The
\defng{double circle} has \ts $12^{k+o(k)}$ \ts triangulations,
see~\cite{HN97,BFGK26}.  For the \defng{double chain} of
Garc\'ia, Noy and Tejel~\cite{GNT00}, the two outer polygons and
the strip between them give
\[
              C_{k-2}^2 \. \binom{2k-2}{k-1} \. = \. 8^{2k+o(k)} \ts.
\]
The binomial coefficient counts monotone lattice paths.  We use
this factor to detect a prescribed edge.

For every set in general position, Aichholzer et al.~\cite{AAH16}
proved the lower bound \ts $t(P)=\Omega(2.631^n)$ \ts and Sharir and
Sheffer~\cite{SS11} proved the upper bound \ts $t(P)\le 30^n$,
see also~\cite{ACNS82,AHN04,SS03,SW06}.  Thus the answer has
linear bit length.  For sets with many triangulations, the
constructions in~\cite{AHH07,DSST13} were improved by Rutschmann
and Wettstein~\cite{RW23}, who obtained \ts $\Omega(9.08^n)$ \ts
using Koch chains.

\smallskip

\subsection{Counting without listing}
The distinction between listing and counting is already explicit
in~\cite[$\S$3.4.2]{DRS10}.  Reverse search, due to Avis and
Fukuda~\cite{AF96}, traverses the flip graph without storing the
set of previously visited vertices.  Aichholzer~\cite{Aic99} used
a different property.  A generic line determines a unique
\defng{triangulation path} in each triangulation.  One can sum over
these paths and multiply the numbers of completions in the regions
they separate.  Uniqueness is essential here.  A short separator
that can be chosen in many ways would lead to overcounting.

Ray and Seidel~\cite{RS04} developed a dynamic programming approach.
Alvarez, Bringmann, Curticapean and Ray~\cite{ABCR15} gave an
\ts $n^{O(k)}$ \ts algorithm, where \ts $k$ \ts is the number of convex layers
obtained by repeatedly removing the vertices of the convex hull.
In particular one can count in polynomial time for bounded \ts $k$.
Alvarez and Seidel~\cite{AS13} gave an \. $O(n^2 2^n)$ \. algorithm
by aggregating partial triangulations with the same possible
continuations.  This was the first provable improvement over enumeration
for every sufficiently large set in general position.
Their algorithm also allows prescribed edges.

Marx and Miltzow~\cite{MM16} obtained a subexponential bound of
\. $n^{O(\sqrt n)}$ \. by finding canonical separators in layers of the
\emph{triangulation}.  The layers depend on the edges chosen,
unlike the convex layers of the input.  This distinction allows
one to use small separators while counting each triangulation
exactly once.  Theorem~\ref{th:main} is consistent with this result.
The degree of the polynomial in our reduction is large and the
reduction gives no matching lower bound on the running time.

Approximation raises a different issue.  Alvarez, Bringmann, Ray
and Seidel~\cite{ABRS15} used separators to obtain a subexponential
approximation factor in subexponential time.  Karpinski, Lingas and
Sledneu~\cite{KLS18} gave a quasi-polynomial time approximation
scheme for \. $t(P)^{1/n}$\ts.  A factor of \. $1+\varepsilon$ \. for the base
allows a factor of \. $(1+\varepsilon)^n$ \. for the count.  Our argument
requires exact oracle answers.

\smallskip

\subsection{Local counting formulas}
Bacher and Mouton~\cite{BM10} replaced the sides of a convex polygon
by small perturbations of subdivided sides, called \defng{near-edges}.
They associated a polynomial with each near-edge and expressed the
number of triangulations in terms of these polynomials.
Rutschmann and Wettstein~\cite{RW23} introduced upper and lower
triangulation polynomials for chains.  The edges between consecutive
points of a chain are unavoidable, so one can count the two sides
separately.  This is particularly effective for iterated convex
and concave sums, see~$\S$\ref{s:projection}.

Bui~\cite[Def.~22 and Props.~23--25]{Bui25} unified these approaches.
His \defng{joint triangulation polynomial} keeps track of an upper and
a lower path at the same time.  We use exactly this polynomial in
$\S$\ref{s:projection}.  In general the two lengths are dependent,
as the example in~$\S$\ref{s:affine} illustrates.
Bouvel, F\'eray, Goaoc and Koechlin~\cite[$\S\S$7--8]{BFGK25}
gave a decomposition of order types and a binomial counting rule
for joining two configurations at distinguished points.
Their subsequent work~\cite[Prop.~3.3]{BFGK26} gives a bivariate
product rule for joins and meets of rooted chirotopes.  In the
realizable case the two degrees there are the two path lengths
here, each increased by one.  We give the path description below
to keep track of \emph{where} a prescribed edge meets a path.
We also need to replace points simultaneously at arbitrary vertices
of a triangulation which is itself unknown.

A second ingredient comes from \defng{wheels},
point sets with exactly one interior point.  Randall, Rote, Santos
and Snoeyink~\cite[Lemmas~1 and~3]{RRSS01} computed the change in
the number of triangulations as the interior point crosses a diagonal.
The change depends only on the numbers of vertices on its two sides.
We refine their calculation by the two path lengths.  A term invisible
in the ordinary count gives the distinct interpolation arguments
in Lemma~\ref{l:affine}.

\smallskip

\subsection{Restrictions and hardness}
For a simple polygon, fixing a boundary edge and summing over
the triangle on that edge gives a polynomial-time recursion,
see e.g.~Epstein and Sack~\cite{ES94}.  Holes change the problem.
Eppstein~\cite{Epp20} proved \ts $\shp$-completeness under Turing
reductions by encoding independent sets in an arrangement of
segments and then thickening the segments into a polygon with holes.
The count is dominated by triangulations in which a maximum number
of the resulting thin regions are traversed lengthwise.
In~$\S$\ref{s:geometry} we use the counting part of his proof.
We need additional control of the slopes of the boundary edges
and of visibility \emph{outside} the polygon.

Chambers, Ophelders, Schenfisch and Sollberger~\cite{COSS26}
proved \ts $\shp$-hardness when the numbers of neighbors in the four
cardinal directions are specified at every vertex.  In a different
direction, Mulzer and Rote~\cite{MR08} proved that finding a
triangulation of minimum total edge length is NP-hard.  None of these reductions yields the unweighted count
directly.  For example, summing over prescribed degree data could
involve exponentially many summands.  Proposition~\ref{p:step} removes a family of prescribed edges
at polynomial cost.

Finally, Chan and Pak~\cite[$\S$6.7]{CP24} asked about the range of the
same function \ts $t$.  Their Conjecture~6.4 asserts that every sufficiently
large integer occurs.  A parsimonious reduction from a counting problem
attaining all positive integers would imply such a statement.  The
interpolations below combine many counts, so they give no such
conclusion.

\medskip

\section{Prescribing edges in a bounded number of directions}\label{s:geometry}

The number of successive reductions in our proof depends on the number
of directions of the prescribed segments.  We need the following
strengthening of the polygon construction in~\cite{Epp20}.

\smallskip
\begin{lem}\label{l:geometry}
Computing \ts $t(P;F)$ \ts is \ts $\shp$-hard under polynomial-time Turing
reductions, even with the following restrictions.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
\item[$\circ$] The convex hull is a triangle, and every endpoint of \ts $F$ \ts is
interior.  The graph of \ts $F$ \ts has maximum degree two.
\item[$\circ$] The segments in \ts $F$ \ts are partitioned into a constant number of
matchings.  Each matching consists of parallel
segments on distinct supporting lines.  Edges incident to a common
vertex are nonparallel.  The directions are rational, and two
vertices of \ts $P$ \ts lie on a line parallel to a matching only when they
are the two endpoints of one of its edges.
\end{itemize}
The reduction computes both the coordinates and the partition in
polynomial time.
\end{lem}
\smallskip

\nin\emph{Proof of Lemma~\ref{l:geometry}.}
We first reduce to counting independent sets in subgraphs of the
square grid.  The grid serves only to bound the number of different
local arrangements of segments.  We then thicken these arrangements
and show that only the long sides of the resulting regions have
to be prescribed.

\smallskip

\subsection{Subdivisions on a grid}
We start by counting independent sets in a connected cubic plane graph
\ts $G$ \ts with \ts $m$ \ts edges.  Xia, Zhang and Zhao~\cite[Thm.~9]{XZZ07}
proved hardness for counting vertex covers, even in bipartite cubic
planar graphs.  Complements give independent sets, and the counts
multiply over connected components.  A plane embedding can be
computed in polynomial time.  Use a planar orthogonal grid drawing of
polynomial size~\cite{TT89}.  Let \ts $B$ \ts be the largest length of an
edge in grid units, counting all straight portions of its drawing.
For each \. $j=0,\ldots,m$ \. we can replace all edges by simple grid
paths of the same length \. $L=DB+2j$\ts, where \. $D=1200(B+m+1)$\ts.

Indeed, scale by \ts $D$ \ts and subdivide into unit steps.  In the middle
third of the first scaled unit segment of each old edge, make up to
\ts $D/12$ \ts rectangular detours of width one and integer heights between
\ts $0$ \ts and \ts $D/8$, on one side.  Use disjoint bases separated by at least
one unit.  These rectangles lie in private boxes, since their bases
are at least \ts $D/3$ \ts from both ends of the scaled segment and the
original drawing was on the grid.  Each detour adds twice its height,
and \. $D^2/48\ge DB+2m$\ts.  As all scaled lengths are even, we can
attain the prescribed length for every edge.

Let \ts $G_L$ \ts denote this subdivision.  With states unoccupied and
occupied, the edge matrix is
\[
 M \, = \, \begin{pmatrix}1&1\\1&0\end{pmatrix},
 \qquad M^L \, = \, F_L M+F_{L-1}\,I \ts,
\]
where \. $F_0=0$\ts, \. $F_1=1$ \. are the initial Fibonacci numbers.
Summing over the internal vertices of each path gives the edge matrix
\ts $M^L$.  Thus the count for \ts $G_L$ \ts divided by \ts $F_L^m$ \ts equals
\. $f_G(F_{L-1}/F_L)$\ts, where \ts $f_G$ \ts is the polynomial of degree at most \ts $m$ \ts
given by
\[
  f_G(x) \ := \ \sum_{\sigma:V(G)\to\{0,1\}}
               \. \prod_{uv\in E(G)} (M+xI)_{\sigma(u),\sigma(v)} \,.
\]
At \. $x=0$ \. this counts the independent sets of \ts $G$.  The arguments are distinct
by coprimality of consecutive Fibonacci numbers and strict increase
of the denominators here.  Interpolation takes polynomial time.
In particular, it suffices to treat finite connected subgraphs of the
square grid with degrees two and three.  Edges between adjacent grid
vertices need not all be present.

\smallskip

\subsection{Arrangements in a fixed set of directions}
We adapt the red--blue arrangements of Eppstein~\cite{Epp20}.
Each blue segment crosses just two reds, and the crossings along each
red are blue, red, blue in that order.  All crossings are proper and
pairwise, and the union is connected.

Here are explicit local choices.  We use auxiliary points called guides.
At each vertex take one guide
in each sector between consecutive incident edges, on its angle
bisector at \. $\ell_\infty$-distance \. $\varepsilon$ \. from the vertex.
Fix a sufficiently small positive rational \. $\varepsilon$\ts, say \ts $1/100$.
On each grid edge take two more guides, at fractions \ts $2/5$ \ts and \ts $3/5$.
For each grid edge draw from either endpoint's two adjacent sector
guides to the edge guide at distance \ts $3/5$ \ts from that endpoint.
These four preliminary red segments have one proper crossing on
each side of the edge, between the two reds arriving from opposite
ends on that side.  We will separate the preliminary segments
at their common ends before introducing the blue segments.

To verify the incidences, consider a horizontal unit edge from
\. $(0,0)$ \. to \. $(1,0)$\ts.  The upper red segments start at
\. $(a\varepsilon,\varepsilon)$ \. and \. $(1+b\varepsilon,\varepsilon)$\ts,
where \. $a,b\in\{-1,0,1\}$\ts, and end at \. $(3/5,0)$ \. and \. $(2/5,0)$\ts,
respectively.  Their vertical order reverses between \ts $2/5$ \ts and \ts $3/5$.
The same holds below.  Away from the vertex squares of radius
\. $\varepsilon$ \. the strips for different grid edges have disjoint
interiors.  At a vertex the sector angles are \ts $90^\circ$, \. $180^\circ$ \. or \. $270^\circ$\ts.  In a right angle the two rays from the sector guide
leave its square immediately.  For a straight angle they run in
opposite directions in horizontal projection after rotation.  For a reflex angle
with incident edges east and north, the guide is southwest, the east
arm stays below the horizontal axis and the north arm stays to the
left of the vertical axis.  In every case the rays meet only at their
common guide, and the different sectors are disjoint.

At each guide there are two noncollinear outgoing rays.
Trim both red segments at a small fraction \ts $\rho$ \ts of their respective
lengths from the guide.  Join the points at fraction \ts $2\rho$ \ts by a
blue segment and prolong it slightly past both crossings.  Since
there are just finitely many local configurations, a single small
rational \ts $\rho$ \ts and a single rational relative prolongation suffice
for all of them.  The two red--red crossings lie away from the guides, so these
changes preserve them.  We obtain a red--blue arrangement in the sense
of~\cite[Def.~3]{Epp20}, with directions from a fixed finite set,
see Figure~\ref{f:red}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.82cm,y=.82cm,line cap=round,font=\small]
  \draw[black!40,densely dashed] (-8,0)--(8,0);
  \foreach \x in {-8,0,8}{\fill (\x,0) circle (1.6pt);}
  \foreach \a in {-1,1}{
    \begin{scope}[xscale=\a]
    \foreach \b in {-1,1}{
      \begin{scope}[yscale=\b]
        \draw[darkred,very thick] (.24,1.045)--(4.56,.055);
        \draw[darkred,thick] (7.76,1.045)--(3.44,.055);
      \end{scope}
    }
    \draw[darkblue,very thick] (4.32,-.175)--(4.32,.175);
    \draw[darkblue,very thick] (3.68,-.175)--(3.68,.175);
    \end{scope}
  }
  \foreach \x in {-8,0,8}{
    \foreach \b in {-1,1}{
       \draw[darkblue,very thick] (\x-.77,.99*\b)--(\x+.77,.99*\b);
    }
  }
  \node[below] at (0,0) {$v$};
\end{tikzpicture}
\caption{The two incidences at a vertex \ts $v$ \ts of degree two.
The four red segments leaving \ts $v$ \ts and the four blue segments
crossing them form an alternating \ts $8$-cycle.  The transverse scale
is enlarged.}\label{f:red}
\end{figure}

Make one vertex for every segment and one edge for every
red--blue crossing.  This graph is a disjoint union of alternating
cycles, one of length \ts $4d$ \ts for each vertex of degree \ts $d$.  The blues
at the edge guides connect the two red arms of each incidence, and
the blues at the sector guides connect consecutive incidences.
If there are \ts $N$ \ts reds there are also \ts $N$ \ts blues.  A noncrossing set contains at most half the vertices of
each cycle, so it has at most \ts $N$ \ts members.  Taking all blues attains
this bound.  Equality forces one whole color class on each cycle.  The red--red crossings forbid
choosing red on adjacent cycles and impose no other conditions.
Hence these maximum sets are in bijection with the independent sets
of \ts $G_L$.

\smallskip

\subsection{Separation and the ends of the tubes}
Translate the segments independently by small rational amounts
along rational normals to their respective lines, preserving all proper incidences
and their order.  Make parallel supporting lines distinct, avoid
triple concurrence of nonparallel lines, and keep endpoints off all
other lines.  We call a crossing or an endpoint a site.  We may
also move each endpoint slightly along its segment so that no endpoint
belongs to the segment joining any two other sites.  Indeed, the
only unavoidable collinearities involving an endpoint are those on
its own line, where it is extreme.  These choices can be made by
avoiding finitely many affine equalities.  In the endpoint step one
can choose the endpoints successively, with the crossings already
fixed, avoiding the lines of all previously chosen pairs except the
endpoint's own line.  All these perturbations preserve the directions.

\smallskip
We now use the tubes and lenses of~\cite[$\S$4]{Epp20}.
Thicken each segment into a very narrow tube with two strictly
convex walls, interrupted where other tubes cross it.  At a crossing
the four corners are common to the two tubes.  At either end join
the two walls by a chain bending slightly into the tube, called a
lens.  Use \ts $a$ \ts vertices on each blue lens and \ts $a+b$ \ts on each red
lens, including the end vertices.  The tube walls between consecutive
crossings, or a crossing and an end, each consist of one edge.
We verify Eppstein's visibility conditions and show that
only the wall edges need to be prescribed.

\smallskip
\nin\emph{Walls.}
Choose a small common width parameter \ts $w$.  For each direction
choose fixed rational orthogonal axes \. $(x,y)$ \. of equal scale with
the segment parallel to the \ts $x$-axis, and translate to make it
a segment of \. $y=0$\ts.  The lengths in these coordinates are bounded
by a constant \ts $D_0$.  Construct each tube by taking the region
between two piecewise linear graphs starting at heights \ts $w$ \ts and
\ts $-w$ \ts at the left end.  On each graph make one change of slope
where it meets the axis of each successive crossing segment.
Use slopes \ts $w\eta_i$ \ts with the rational constants \ts $\eta_i$ \ts strictly
decreasing on the upper wall and strictly increasing on the lower
one.  Take \. $|\eta_i|<1/(10D_0)$\ts, choosing distinct constants for
each side and rank of each direction.  Only constantly many are
needed.  In particular, all wall heights have absolute value
between \ts $w/2$ \ts and \ts $2w$ \ts for small \ts $w$.

At each crossing the change of slope occurs strictly inside the
other tube.  Indeed, the crossing angles are bounded away from zero,
the graph slopes are \ts $O(w)$ \ts and the graphs meet the other axis at
distance \ts $O(w)$ \ts from the original crossing.  Each graph passes
transversely through the two opposite walls of the other tube, once
on each side of its change of slope.  The portions between these
intersections are removed, leaving one straight edge per wall
between successive openings or between an opening and a terminal.
Across each opening the slope of the missing chord is strictly
between the slopes on its two sides.  The four corners occur in cyclic order on both closed
tubes.  The two closing chords of one tube and the two of the
other bound a quadrilateral contained in their overlap.  Consequently each tube with
its openings closed has strictly convex walls.  Every remaining
wall edge has precisely the direction specified by its prescribed
slope in these coordinates.

\smallskip
\nin\emph{Lenses.}
At a terminal site tilt the line joining the two wall ends
slightly away from the transverse direction, avoiding all directions
from that site to other sites.  For example, intersect both terminal wall lines
with \. $x=x_0+\tau y$\ts, where \ts $x_0$ \ts is the terminal abscissa and
\ts $\tau$ \ts a small generic rational.
Space the lens vertices evenly along this chord, with a strictly
concave quadratic displacement of size \ts $o(w)$ \ts toward the opposite
end of the tube.  For sufficiently small \ts $w$, all directed secants
in the order along the lens have the same side test on each
fixed outside site and on all vertices near that site.  All points of the opposite lens
and all wall corners of this tube lie strictly on the inward side
of every lens secant.  Consequently nonadjacent points of a lens
cannot see one another inside the polygon.  Each lens vertex sees
the opposite lens and every wall corner of the tube, by strict wall
convexity and the secant condition.  Equivalently, before removing
the two small terminal caps the tube with its openings closed is
convex, and the indicated segments avoid both removed caps.

\smallskip
\nin\emph{Visibility.}
The union is a polygon with holes.  Away from
crossings we have disjoint thin strips with terminal caps, and at
a crossing two strips overlap, giving the four
specified boundary corners.  Two vertices visible within the
polygon must belong to a common tube.  Indeed, their sites otherwise
lie on no common segment of the arrangement, and the straight segment
between the sites cannot be contained in the arrangement.  Each site lies only
on the supporting lines of its incident segments.
Among \ts $2N+1$ \ts equally spaced interior test points on the joining
segment, at least one misses all \ts $2N$ \ts lines.  Taking \ts $w$ \ts small
enough preserves this obstruction for all pairs.
Together with the construction of the walls and lenses, this
verifies that the gadgets satisfy P1--P3 of~\cite[Def.~9]{Epp20}.
In $\S$\ref{s:geometry}, the numbering for~\cite{Epp20} refers to
the \href{https://arxiv.org/abs/1903.04737}{preprint version}.

Observe also that the consecutive edges of every lens are unavoidable
even in the full point set.  The vertices of the lens themselves
are in convex position and consecutive edges are hull edges of this
small set.  No segment joining two vertices outside
the lens meets its small neighborhood, by the endpoint condition.
A segment from an outside vertex to a point of the lens cannot cross
a consecutive lens edge, since the outside vertex lies on the same
side of every directed lens secant ordered along the lens.  For
example, if its lens endpoint is earlier than both ends of the
consecutive edge, both ends are on the same side of this segment,
and likewise for a later endpoint.  Thus these edges need not be
included in \ts $F$.

\smallskip

\subsection{Counting and separating the boundary edges}
Write \ts $Q$ \ts for this polygon.  Take \. $a=3N^2$\ts, \. $b=2N$\ts.
We use the counting part of~\cite[Sec.~4]{Epp20}, which applies
to any red--blue arrangement with the stated crossing properties.
In particular the lengths of its alternating cycles need not agree.
For clarity, a segment is active if a triangle on a lens edge has
its third vertex on the opposite lens.  Active segments cannot
cross.  By a maximum set we mean a noncrossing set of \ts $N$ \ts segments.
For any maximum set with \ts $r$ \ts reds the number of
triangulations with precisely that active set is the same computable
integer \ts $q_{N,r}$, for \. $0\le r\le N/2$\ts.  The active tubes separate off simple polygons and
leave only lens regions, quadrilaterals and the fixed regions at
crossings of two inactive reds.  More precisely, if \. $\alpha,\beta$ \. count the active triangulations
inside a closed blue and red tube, respectively, and \ts $\gamma$ \ts counts
the triangulations of the central twelve-sided polygon at an inactive
red--red crossing, the count is
\[
 q_{N,r} \, = \, \alpha^{N-r}\beta^r\gamma^{(N-2r)/2}
          a^{2r}(a+b)^{2(N-r)}2^{3r} \ts.
\]
Here is how the factors arise.  Removing the active tubes leaves
two terminal regions for each inactive tube.  Each terminal region has \ts $a$ \ts choices if blue and \ts $a+b$ \ts if red.  Exactly \ts $r$ \ts
inactive reds cross active reds.  Each of these inactive reds
leaves two quadrilaterals and each of the \ts $r$ \ts inactive blues
leaves one.  The remaining \ts $N-2r$ \ts inactive reds cross in pairs,
giving the indicated power of \ts $\gamma$.

The numbers \. $\alpha,\beta$ \. can be computed by the usual simple
polygon recursion, keeping one bit for the occurrence of a triangle
on a lens edge meeting the other lens.  The count \ts $\gamma$ \ts has
constant size.  The visibility conditions make these three numbers
independent of the positions of the tubes.
By~\cite[Lemmas~19, 21--22, Cor.~20 and $\S$4.5]{Epp20},
\[
 \frac{q_{N,r}}{q_{N,r-1}} \, = \, \Theta(2^{4N}),\qquad
 \log_2 q_{N,0} \, = \, 2aN+O(N\log N) \ts.
\]
All nonmaximum sets together contribute at most
\. $2^{2(a+b)(N-1)+O(N\log N)}$ \. triangulations.
The last bound is \. $2^{-2N^2+O(N\log N)}q_{N,0}$\ts.
For large \ts $N$ \ts the nonmaximum sets contribute less than
\ts $q_{N,0}/2$, and the maximum sets with fewer than \ts $r$ \ts reds
contribute at most \ts $2^{2N}q_{N,r-1}<q_{N,r}/2$ \ts for \ts $r\ge1$.
Thus their combined contribution is less than \ts $q_{N,r}$
for every \ts $r\ge0$.  Starting with \. $r=N/2$\ts, divide
the count for \ts $Q$ \ts by \ts $q_{N,r}$.  The integer quotient counts the
maximum sets with \ts $r$ \ts reds.  Repeat with the remainder and \ts $r-1$ \ts
until \. $r=0$\ts.  Summing the quotients gives the desired count.
Bounded sizes can be treated directly.

\smallskip

\subsection{Removing the exterior and the holes}
Use as \ts $F$ \ts precisely the wall edges, omitting all lens edges.
Group them by the direction of their original segment, the wall
side and the ordinal number along that side.  There are at most
eight classes per original direction.  Each class consists of
parallel edges, at most one per tube, and parallel axes have
distinct intercepts.  Taking \ts $w$ \ts sufficiently small makes the
supporting lines distinct and the different classes nonparallel.
The graph has maximum degree two since these are polygon boundary
edges.  Each vertex of degree two comes from a transverse crossing.

Enclose the construction in a large triangle, chosen generically at
the site stage.  Its vertices are included among the outside points
when avoiding lines through terminal sites and choosing the lens
tilts.  This leaves the lens edges unavoidable.  Write \ts $P$ \ts for the
polygon vertices together with the three new vertices.  To achieve
general position while keeping the directions, vary independently
the intercepts of all wall edges by tiny amounts.  Every corner
shared by two wall edges is the intersection of their lines.
At a vertex of degree one vary also its parameter along its line.
All other points can vary freely.

Here is why this perturbation suffices.  The positions are affine
functions of the parameters.  Two vertices not joined by a wall
edge depend on disjoint sets of parameters, each allowing motion
in a neighborhood in the plane.  For three vertices with at most
one induced edge there is an isolated vertex, so collinearity is
avoidable.  For a path of length two, nonparallelism precludes
collinearity, and the same holds for a triangle.  Thus each forbidden
parallelism or collinearity is the zero set of a nonzero polynomial.
All strict conditions persist, including the wall turns across
each opening and unavoidability of the lens edges.

The count \ts $t(P;F)$ \ts equals the count in \ts $Q$ \ts times the counts inside
its holes and in the annulus outside its outer boundary and inside
the triangle.  The holes are simple polygons.  For the annulus, fix
one side of the triangle and sum over the third vertex of the
triangle incident to this side.  This vertex lies on the inner
boundary.  Test that the two new sides lie in the annulus and the
open triangle is empty.  Removing the triangle cuts the annulus to
a disk with two boundary occurrences of the chosen vertex.  Use
the ordinary interval recursion on this boundary list, requiring
each diagonal to lie in the disk with the correct local sector at
each end.  The two occurrences represent disjoint sectors at the repeated
vertex.  A legal diagonal has its open part in the interior of
the disk and meets the prescribed sectors at its ends.  A pair of
occurrences with the same geometric location cannot be joined.
Each legal diagonal separates the disk into the subpolygons
specified by the two resulting boundary intervals.  Thus the
usual recursion, summing over the third vertex of the triangle
on a fixed boundary edge, applies.  Require three distinct
geometric vertices and test that the interior of this triangle
lies in the subpolygon.  Each nondegenerate triangle has a unique
choice of the appropriate occurrence at the repeated vertex.
This counts the annular triangulations once each in polynomial time.
All factors are positive, so exact division gives the count in \ts $Q$.

\smallskip

\subsection{Precision}
The geometric construction uses a fixed list of rational local
templates.  The number of points is \. $O(N(a+b))$\ts.
The small translations and the endpoint adjustments can be chosen on
rational grids with polynomially many candidates per coordinate, by
avoiding the finitely many forbidden line incidences described above.
The enclosing triangle and the lens tilts admit the same choice.
All separation tests at the sites involve rational determinants or
distances to fixed segments, with polynomial bit size.  To select \ts $w$ \ts
one can use successive inverse powers of two.  Each tube uses only
constantly many changes of slope, hence a bounded number of rational
operations per coordinate.  The incidence, slope, convexity and
visibility tests use polynomially many signs of bounded-degree
polynomials in \ts $w$ \ts with rational coefficients of polynomial bit size,
taking the quadratic lens displacement to have size \ts $w^2$.  Comparison
with the first nonzero coefficient shows that polynomially many
halvings suffice.  In the final perturbation take a box small enough
to preserve all the strict inequalities by the same determinant
bounds.  Fix the parameters successively on a rational grid,
avoiding values that make a remaining nonzero polynomial identically
zero.  Each condition excludes at most two values per step, and all
coefficient tests and the chosen coordinates have polynomial bit
cost.  This completes the proof of Lemma~\ref{l:geometry}.\hfill$\square$

\medskip

\section{Replacing points by small configurations}\label{s:projection}

In this section we return to an arbitrary point set \ts $P$.
We count triangulations after replacing each point by a small
configuration.  There are three choices to make.  We choose a triangulation
on the original points, a pair of paths with a triangulation between
them at each original point, and a triangulation of a strip along each
original edge used.  The last choice is illustrated in
Figure~\ref{f:strip}.

\smallskip

\subsection{The local data}
Start with a finite planar set \ts $P$ \ts in general position, with at least
three points.  At each \ts $p\in P$ \ts choose local coordinates, with origin
at \ts $p$, in which all other points of \ts $P$ \ts are off the horizontal axis.
Replace \ts $p$ \ts by a small copy of a configuration \ts $S_p$ \ts in general
position with distinct abscissae, using the map
\[
             (x,y)\longmapsto (\epsilon x,\epsilon^2 y)
\]
in these coordinates.  The two axes at each point are perpendicular, with the same scale
and positive orientation.  A point left unchanged is a singleton.
We call the points of \ts $P$ \ts the centers.  Write \. $n=|P|$ \. and take \. $\epsilon>0$ \.
sufficiently small.  Thus orientations of triples at three distinct
centers agree with those of the centers.  All points at a different
center see a given configuration from above all its secants or from
below all its secants, according to the sign of the local ordinate
of that other center.

The \defn{joint triangulation polynomial} of \ts $S_p$,
see~\cite[Def.~22]{Bui25}, counts the following objects.  Choose
two noncrossing \ts $x$-monotone paths from the first to the last point,
one weakly above the other.  They may share vertices and edges.
Require every point of \ts $S_p$ \ts to lie on or between the paths.
Triangulate the region between them using all these points.  Common edges
of the paths require no triangles.  A choice with \ts $a$ \ts upper and
\ts $b$ \ts lower edges contributes \ts $z^a w^b$.  We call this polynomial
the \defn{profile} for short.  A singleton has profile \ts $1$.
For a product \ts $U(z)V(w)$ \ts we write \. $(U,V)$\ts.  If a specified point must serve as the end of an
external edge, we also record its position on the appropriate path,
numbering vertices from zero.  We call such a point a \emph{marker}.
The marker must belong to the path in question.
In the marked polynomial keep separate coefficients for each possible
list of marker positions.  Call a side \defn{exposed} if no other
center lies on that side of the local axis.

\smallskip
\begin{lem}[{\rm \defn{Projection rule}}]\label{l:projection}
With the hull lengths on exposed sides fixed, the number of
triangulations after replacement is linear separately in the
profile at each center, including the marker data when prescribed.  More explicitly, sum over triangulations
\ts $T$ \ts of \ts $P$ \ts and over the local choices just described.  At each center,
on each side, list the neighbors of \ts $T$ \ts on that side in angular order
from the negative to the positive horizontal ray through that half-plane.
Partition the edges of the corresponding path, in order, into one
consecutive part per neighbor.  Parts of length zero are allowed.
A side has no neighbor precisely when it is exposed.
On an exposed side require the path to be the corresponding
convex hull path of \ts $S_p$.  Equivalently, extract the coefficient
at its length, since every vertex of this hull path must occur on
the chosen path and no extra vertex can occur at that length.

For \ts $pq\in T$, let \ts $i,j$ \ts be the lengths assigned to this edge at
\ts $p,q$.  The factor for this edge is
\[
                              \binom{i+j}{i} \ts.
\]
Multiply these factors and sum over the partitions.  If specified
edges between markers are required, their projections must lie in
\ts $T$.  At each such edge count only the monotone lattice paths in
the \ts $i$ \ts by \ts $j$ \ts rectangle visiting the required pair of positions.
In both lists read the vertices in increasing order of projection
on a common normal to \ts $pq$.  A position outside its assigned
part gives zero.
\end{lem}
\smallskip

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line join=round,font=\small]
  \foreach \i/\y in {0/.12,1/.19,2/.21,3/.16,4/.04}
    \coordinate (u\i) at (1.38*\i,\y);
  \foreach \j/\y in {0/2.08,1/1.94,2/1.91,3/2.03}
    \coordinate (v\j) at (.26+1.70*\j,\y);
  \draw[thick] (u0)--(u1)--(u2)--(u3)--(u4);
  \draw[thick] (v0)--(v1)--(v2)--(v3);
  \foreach \i/\j in {0/0,1/0,2/0,2/1,3/1,3/2,3/3,4/3}
   {\draw[darkblue] (u\i)--(v\j);}
  \draw[darkred,very thick] (u2)--(v0);
  \foreach \i in {0,...,4}
   {\fill (u\i) circle (1.7pt) node[below] {$u_{\i}$};}
  \foreach \j in {0,...,3}
   {\fill (v\j) circle (1.7pt) node[above] {$v_{\j}$};}
  \begin{scope}[shift={(8,0)},x=.73cm,y=.67cm]
  \draw[step=1,black!28,very thin] (0,0) grid (4,3);
  \draw[darkblue,very thick] (0,0)--(2,0)--(2,1)--(3,1)--(3,3)--(4,3);
  \foreach \i/\j in {0/0,1/0,2/1,3/1,3/2,3/3,4/3}
    \fill[darkblue] (\i,\j) circle (1.5pt);
  \fill[darkred] (2,0) circle (2.3pt) node[below] {$(2,0)$};
  \node[below] at (0,0) {$(0,0)$};
  \node[above] at (4,3) {$(4,3)$};
  \end{scope}
\end{tikzpicture}
\caption{A strip with four steps on one side and three on the other.
The bridge \ts $u_2v_0$ \ts corresponds to the visit to \. $(2,0)$\ts.
There are \. $\binom{5}{2}=10$ \. paths through this point.}\label{f:strip}
\end{figure}

\begin{proof}
Call the points in a replacement \defn{local} to its center, and an
edge between different replacements a \defn{bridge}.  Write \ts $P'$ \ts for
the enlarged point set.  We first identify the two local paths.
Then a single edge count will force both the triangulation on the
centers and the lattice paths in the strips.

\smallskip
\nin\emph{The local paths.}
Fix a center with at least two local points.  Work in its coordinates
and consider the horizontal band \. $|y|\le C\epsilon^2$\ts, with \ts $C$ \ts
large enough to contain all its local points strictly.  If a distant
point lies above, the triangle joining it to the first and last
local points covers the midpoint of every gap between consecutive
abscissae on the top of the band.  Indeed, the sides move
horizontally by \. $O(\epsilon^2)$ \. across the band, whereas the gaps
are of order \ts $\epsilon$.

Consider the face of a triangulation covering such a midpoint.
It must have two local vertices and one distant vertex above.
To see this, a face with no local vertices stays away from the
center: its limiting triangle either misses the center, or contains
it strictly in the interior, which violates emptiness for small
\ts $\epsilon$.  A center cannot lie on a limiting edge by general
position.  A face with just one
local vertex and two distant vertices on the same side stays within
\. $O(\epsilon^2)$ \. of that local abscissa in the band.  If the two
distant vertices are on opposite sides, their rays enclose one
of the two horizontal directions strictly.  The local vertex must
be extreme in that direction, since otherwise the face would contain
another local point.  Such a face misses the midpoints as well.

The local edge of the covering face spans the gap.  Conversely this
face covers the midpoints of all the gaps spanned by the edge, by
the same estimate.  No midpoint is on a bridge, since its distance in abscissa
from every local point is of order \ts $\epsilon$.  Thus the intervals of
gaps partition the list
and their edges concatenate into a monotone path.  No local point
lies above this path, since it would be inside the corresponding
face.  An upward bridge starting strictly below the path would
cross it.  The same argument applies on the lower side.
If there is no distant point on one side, the path there is just
the local hull path.  Between the paths all faces are local, since
a bridge cannot cross a path or enter the region at a path vertex
by the secant condition.  This gives precisely the local objects
in the statement.

\smallskip
\nin\emph{The strips.}
Project all bridges to the centers, retaining just one copy of each
edge.  The resulting graph \ts $G$ \ts is noncrossing, since a proper crossing
would persist before projection.  At each center the contacts of
the bridges to one neighbor span an interval of the corresponding
path, possibly a single vertex.  These intervals occur in angular
order with disjoint interiors.  Indeed, reversing the order of two
distinct contacts and two distinct directions forces a crossing,
as is seen by the orientation tests at the two contacts.

For a projected edge \ts $pq$, order both intervals by increasing
projection onto the same normal to \ts $pq$.  This either preserves or
reverses each local order, since the local axes are transverse to \ts $pq$.
If the lengths are \ts $i,j$, the bridges form a chain in the rectangle
\. $\{0,\ldots,i\}\times\{0,\ldots,j\}$ \. with the coordinatewise order.
Incomparable pairs would cross.  Hence there are at most \ts $i+j+1$ \ts
bridges, with equality precisely for the monotone unit-step paths
from \. $(0,0)$ \. to \. $(i,j)$\ts.

\smallskip
\nin\emph{Counting edges.}
Write \ts $c$ \ts for the sum of the lengths of the paths on sides with no
distant point.  The hull of \ts $P'$ \ts has \. $|\partial P|+c$ \. edges.
Indeed, the local supporting edges are exactly those on the exposed
paths, by the secant condition.  Each old hull edge has just one
supporting bridge, joining the two extreme contacts on its exterior
side.  To check this last assertion, order the two configurations
by projection on the outward normal to the old edge.  The last point
in each order remains last for all nearby normals.  The bridge
joining them is therefore supporting, and no other bridge between
these configurations is supporting.  A bridge projecting to a
nonhull edge has centers on both sides.

Let \ts $a_p,b_p$ \ts be the two path lengths at \ts $p$.
The local graph has \. $3|S_p|-3-a_p-b_p$ \. edges by Euler's formula,
since the outer walk has length \ts $a_p+b_p$, with common edges
counted twice.  This also holds for a singleton.  Summing gives
\begin{align*}
  3|P'|-3-|\partial P|-c
   &\ \le\ \sum_{p\in P}\bigl(3|S_p|-3-a_p-b_p\bigr)
              +|G|+\sum_{p\in P}(a_p+b_p)-c\\
   &\ =\ 3|P'|-3n+|G|-c
     \ \le\ 3|P'|-3-|\partial P|-c \,,
\end{align*}
where \ts $|G|$ \ts denotes the number of edges.  Equality holds throughout.  Thus \ts $G$ \ts triangulates \ts $P$, the intervals fill their paths and
every strip has a full lattice path.  A zero-length
interval cannot lie inside a positive-length one belonging to a
different neighbor, by the same crossing test.  On a nonexposed
side there is a neighbor even when the local path is a singleton,
since the incident triangles at a vertex of \ts $G$ \ts cover all directions
towards the other centers.

\smallskip
\nin\emph{The converse.}
Draw the prescribed local graphs and the bridges given by the lattice
paths.  Disjoint projected edges stay disjoint.  At a common center
the angular order prevents crossings, and within each strip this is
the monotonicity of the lattice path.  The secant condition keeps
the bridges outside the local graphs.  The same count gives exactly
\. $3|P'|-3-|\partial P'|$ \. edges, so the graph is a triangulation.
The two constructions are inverse.  Requiring a bridge amounts to
requiring its pair of positions on the lattice path.
\end{proof}

\smallskip

\subsection{Joining configurations}
Define the linear operator
\ts $L$ \ts on polynomials by \. $Lz^a=z+z^2+\cdots+z^{a+1}$ \. for \ts $a\ge0$.  For a strictly
concave chain with \ts $a$ \ts edges, that is, all points on its upper hull
in order, the profile is \. $(z^a,L^a1)$\ts.  Indeed the upper path is
forced.  On the lower path each gap of length \ts $d$ \ts in the original
list contributes \ts $C_{d-1}$, with \ts $C_i$ \ts as above.
Equivalently the generating function
in \ts $a$ \ts for paths of length \ts $b$ \ts is \. $(xC(x))^b$\ts, where
\. $C(x)=\sum_{i\ge0}C_i x^i=1+xC(x)^2$\ts.
These are the coefficients \. $[z^b]L^a1$\ts, as follows from the
recurrence for \ts $L$.

\smallskip
Join two flattened configurations at the last point of the first
and the first point of the second.  Choose their slopes in strictly
decreasing order so every nonjoint point of either lies below all
secants of the other.  Call this the \defn{concave sum}, denoted by \ts $\wedge$.
Its profile for factored inputs is
\[
             (U_1 U_2,\ V_1*V_2),
 \qquad
 z^a*z^b \, = \, z^{a+b}+
 \sum_{i=1}^a\sum_{j=1}^b
 \binom{i+j-2}{i-1}z^{a+b+1-i-j} \ts,
\]
with bilinear extension.  For chains this is the rule of Rutschmann and Wettstein~\cite{RW23}.
For the general form see~\cite[Prop.~23]{Bui25} and
\cite[Prop.~3.3]{BFGK26}.  To compare with the last formula,
add two distant vertices above and below the flattened set,
on a vertical line strictly between consecutive abscissae and
beyond all secants on their respective sides.
Join each vertex to every point on its path.  This gives exactly the weak
triangulations in~\cite[Def.~3.1]{BFGK26}, where the edge between
the two new vertices is excluded.  Indeed, if no local edge crosses the excluded edge, we can
add the segment between the two consecutive points bracketing its
abscissa.  This segment misses the fans by the secant condition.  Thus a maximal allowed set triangulates the quadrilateral,
and deleting the two fans recovers the two paths.  The two new degrees are \ts $a+1$ \ts
and \ts $b+1$, giving \ts $zw$ \ts times our polynomial.

Here is a direct proof of the rule for the path lengths.  The upper path passes through
the joint since every edge across the joint passes below it.
Consider such an edge with endpoints in different blocks, neither
at the joint.  By the two secant conditions, precisely the points
strictly between its endpoints in abscissa lie above its line.
Consequently the intervals of all these edges are nested.  If
there is no such edge, the lower paths concatenate.  Otherwise
the face above the innermost one has its third vertex at the joint,
since any other vertex would give a smaller such edge.

Starting with this triangle, successive triangles below it advance
one endpoint at a time until the last edge lies on the lower path.
Cutting off this strip leaves the two local objects.  Conversely,
if the strip uses \ts $i,j$ \ts lower steps in the two blocks, the initial
triangle takes one step on each side.  The remaining \ts $i-1$ \ts and
\ts $j-1$ \ts steps interleave arbitrarily.  A single edge replaces \ts $i+j$ \ts
steps on the lower path.  This proves the formula.

The unit is \ts $1$ \ts and \. $z*D=LD$\ts.  Joining two strictly concave chains
gives another such chain, so \. $(L^a1)*(L^b1)=L^{a+b}1$\ts.
The polynomials \ts $L^a1$ \ts are monic of successive degrees and hence
form a basis.  This proves associativity by bilinearity.

The joint is a marker at upper index \ts $a_1$ \ts if the first upper path
has length \ts $a_1$.  The two extreme points remain the ends of both
paths.  Markers at successive joints are read in their order along
the concatenation.  The reflected formula interchanges the upper
and lower paths.  For a profile that does not factor, apply the rule
term by term.

\medskip

\section{Interpolation by moving a diagonal}\label{s:affine}

In a concave chain the exponent in the upper polynomial and the
number of applications of \ts $L$ \ts in the lower polynomial agree.
We now show how to prescribe these two integers separately.
The next lemma realizes the desired profile as a coefficient
of a polynomial evaluated by counting queries.

\smallskip
\begin{lem}\label{l:affine}
Suppose \ts $N$ \ts configurations or summands in
Lemma~\ref{l:projection} are to have the formal profile
\[
                         (z^m,L^h1),\qquad
                 h \, > \, N+2,\quad m \, > \, 3h\,.
\]
The required value is computable by interpolation from \ts $N+1$ \ts
counts with actual configurations.  We may mark either end of each
summand, including joints of concave sums.  On an exposed side the
length of the hull path of the entire replacement must be constant
over the interpolation samples.  The same assertion holds with
the two sides interchanged.
\end{lem}
\smallskip
\begin{proof}
Let \. $M=m-1$\ts, \. $r=m-h$ \. and \. $d=h-2$\ts.  Take \ts $M+1$ \ts points
\. $P_i=(x_i,1-x_i^2)$ \. in increasing order of abscissa and one further
point \. $X=(0,0)$\ts.  Take \. $x_0<\cdots<x_d<0<x_{d+1}<\cdots<x_M$\ts.
Arrange that
\[
                         x_{i+r} \, = \, -1/x_i
                   \qquad (1 \, \le \,  i \, \le \,  d) \ts.
\]
Thus the \ts $d$ \ts chords \. $P_iP_{i+r}$ \. pass through \ts $X$, since the
intercept of a secant is \. $1+x_i x_j$\ts.  These chords cross in
pairs and have distinct endpoints, see Figure~\ref{f:wheel}.  For instance, take
\. $x_0=-4$\ts, \. $x_1,\ldots,x_d$ \. equally spaced in \. $(-2,-1)$\ts, the
intervening positive abscissae up to index \ts $r$ \ts equally spaced in
\. $(1/4,1/2)$\ts, and \. $x_M=4$\ts.  There are no further zero intercepts,
and \ts $X$ \ts is strictly inside the polygon.  By moving each selected
right abscissa slightly in either direction we can make each of
the \ts $d$ \ts chords pass independently above or below \ts $X$, preserving
all other orientations and all abscissa comparisons.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.62cm,y=.122cm,font=\small,line join=round]
 \foreach \t in {0,1}{
  \begin{scope}[shift={(11.65*\t,0)}]
  \foreach \i/\x in {0/-4.5,1/-3,2/-2.4,3/-1.8,4/.10,5/.34,6/.58,
       7/.82,8/1.06,9/1.30,10/1.54,11/1.78,12/2,13/2.5,14/3.33333,15/4.25}
      {\coordinate (p\i) at (\x,{6-(\x)*(\x)});}
  \draw[black!45] (p0)--(p15);
  \draw[thick] (p0) \foreach \i in {1,...,15}{--(p\i)};
  \ifnum\t=0
   \foreach \i/\j in {1/12,2/13,3/14}{\draw[darkblue,thick] (p\i)--(p\j);}
   \coordinate (X) at (0,0);
   \node[left] at (p1) {$P_1$};
   \node[right] at (p14) {$P_{14}$};
  \else
   \coordinate (X) at (0,.85);
   \fill[darkblue!8] (p2)--(X)--(p13)--cycle;
   \draw[darkblue,thick] (p2)--(X)--(p13)--cycle;
   \draw[darkred,very thick] (p3)--(X)--(p4);
   \node[left] at (p2) {$P_i$};
   \node[right] at (p13) {$P_{i+r}$};
   \node[above] at (p3) {$P_d$};
   \node[above] at (p4) {$P_{d+1}$};
  \fi
  \foreach \i in {0,...,15}{\fill (p\i) circle [radius=1.15pt];}
  \fill[darkred] (X) circle [radius=1.9pt] node[below=3pt] {$X$};
  \end{scope}
 }
\end{tikzpicture}
\caption{Left, three diagonals of span \ts $11$ \ts through \ts $X$ \ts before
perturbation.  Right, the extra upper path through \ts $X$ \ts for \. $i=2$\ts.
The displacement from the diagonal is exaggerated.}\label{f:wheel}
\end{figure}

Start with every selected chord above \ts $X$.  In turn consider
the \ts $d$ \ts configurations obtained by moving just chord \ts $i$ \ts below
\ts $X$.  Only local objects containing that chord can change.  Indeed,
at the collinearity only crossing tests involving this chord can
change.  For an upper or lower boundary path, the side of a point
relative to a path edge can change only if it projects strictly
between its endpoints.  Of the three collinear points only \ts $X$ \ts
does so.  A triangular face that degenerates in the motion must
also use the chord.  This applies to a chord on the boundary of
a local object as well.

\smallskip
We compute the change for local objects containing the chord.
Every other selected chord has one end strictly inside the cap and
one outside, so the two subproblems contain no further selected pair.
At the collinearity \ts $X$ \ts is in the relative interior of the chord.
Thus, after sufficiently small perturbations, it lies in every
triangle on that chord with third vertex on the side to which \ts $X$ \ts
moves, other than \ts $X$ \ts itself.
The cap above the chord has \ts $r+1$ \ts outer vertices.

\smallskip
\nin\emph{Before the move.}
When \ts $X$ \ts lies below the chord the cap has \ts $C_{r-1}$ \ts triangulations.  The upper path
has length \ts $M$.  The lower part is a concave chain with \ts $h$ \ts edges
in which one edge is replaced by two edges through \ts $X$ \ts making an
indentation.  Its lower polynomial is
\[
                          L^{h+1}1-L^h1 \ts.
\]
Indeed, the triangle below the chord must use \ts $X$, as any other
possible triangle would contain it.  Delete this triangle.  To count
the remaining objects, first place \ts $X$ \ts just above the chord in this
lower part alone.  This gives a strictly concave chain of \ts $h+1$ \ts edges.
Avoiding the chord subtracts \ts $L^h1$, by deleting the triangle on the
chord.  On moving \ts $X$ \ts just below the chord, the remaining objects
are exactly those for the indented boundary.  The two edges incident
with \ts $X$ \ts on this boundary stay fixed.  No other crossing or lower
path test changes.

\smallskip
\nin\emph{After the move.}
When \ts $X$ \ts lies above the chord the lower part contributes \ts $L^h1$.
If the upper path follows the hull, the cap contributes
\. $C_r-C_{r-1}$ \. by the same indentation argument.  In detail, the
triangle on the base must use \ts $X$, since it lies sufficiently
close to the relative interior of the base.  Removing that triangle
gives a polygon with one indentation.  Its triangulations are those
of the convex polygon with \ts $r+2$ \ts vertices avoiding the base diagonal.
The only other upper path inserts \ts $X$ \ts between \ts $P_d$ \ts and \ts $P_{d+1}$.
Again the base triangle with \ts $X$ \ts is forced.  The two remaining
convex polygons on the two sides of the base triangle give
\[
                         y_i \, = \, C_{d-i} C_{i+r-d-1} \ts.
\]
Here a degenerate piece consisting of one edge contributes \. $C_0=1$\ts.

\smallskip
\nin\emph{Interpolation.}
Writing \. $G=L^h1$\ts, it follows that the change from the initial
profile is
\[
 z^M\bigl(C_r G(w)-C_{r-1}(LG)(w)\bigr)
                     + y_i z^{M+1}G(w) \ts.
\]
In particular, the \ts $d$ \ts profiles have the form
\. $B(z,w)+y_i z^m G(w)$ \. for a common polynomial \ts $B$.
The end markers, when used, are always at the initial and final
positions of the appropriate path, even when its length changes.
After joining summands, the index of a marked joint is obtained
by adding the upper path lengths of the preceding summands
(or the lower path lengths after reflection).  The exposed lower hull, when required, has length
one in every configuration, so the same identity holds on taking
\. $[w]$ \. there.

The ordinary count is obtained by taking \. $[z^M w]$\ts.
Its change is \. $C_r C_{h-1}-C_{r-1} C_h$\ts, independent of \ts $i$,
in agreement with~\cite[Lemma~3]{RRSS01}.  The coefficient of
\ts $z^{M+1}w$ \ts in the change, on the other hand, is
\ts $y_i C_{h-1}$.

For example, the three chords in Figure~\ref{f:wheel} give
\. $y_1=2860$\ts, \. $y_2=4862$ \. and \. $y_3=16796$\ts.
In general the values \ts $y_i$ \ts increase strictly, since the ratios
\. $C_{j+1}/C_j$ \. increase strictly and \ts $r>2d+2$.
Use the same \ts $i$ \ts in every occurrence.  By Lemma~\ref{l:projection}
and bilinearity of the product rule, the answer is a polynomial of degree at
most \ts $N$ \ts in \ts $y_i$.  Its coefficient of degree \ts $N$ \ts is precisely
the answer with the desired profile at all occurrences.  There
are \ts $d\ge N+1$ \ts distinct arguments, as desired.
\end{proof}

\smallskip
\nin\emph{Rational coordinates.}
All small parameters here can be chosen with polynomial bit length.
The initial abscissae and their reciprocals have this property.
For a perturbation, test the signs of the finitely many orientation
determinants and coordinate comparisons, retaining the sign of
their first nonzero coefficient in the perturbation parameter.
For integer coefficients of absolute value at most \ts $B$, after
clearing denominators, any positive parameter smaller than
\ts $1/(2B+2)$ \ts suffices, by the geometric series bound.  This also
applies to the secant and separation conditions for flattening.
A bounded number of successive levels of replacement preserves
polynomial bit length.  The Catalan numbers in the interpolation
have \ts $O(m)$ \ts bits, so rational interpolation also takes polynomial
time for polynomially bounded sizes.

\medskip

\section{Removing a matching}\label{s:match}

\subsection{Directions}
Under a replacement, edges which were parallel need no longer
be parallel.  We record exactly the property of parallel matchings
that we will use.  For a matching \ts $H$ \ts on \ts $P$, assign to each point a directed local
horizontal axis, with rational direction.  All axes point to the right
in a common coordinate system.  We call the system
\defn{admissible} if the following conditions hold.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
\item[$\circ$] At the ends of each edge of \ts $H$ \ts the axes are parallel to
that edge, with the same orientation.
\item[$\circ$] For any other pair of points, one is strictly above the axis
at the other, and the other is strictly below the axis at the first.
\end{itemize}
A matching is \emph{admissible} if it has such a system of axes.
A matching on distinct parallel lines admits such axes.  At points
off the matching rotate the common direction by a sufficiently small
common angle to resolve ties.  There is no tie with a matched endpoint
by general position.

Admissibility persists when each point is replaced by a small
configuration and each edge of \ts $H$ \ts is lifted to one chosen edge
between the corresponding configurations.  Indeed, for the two
configurations of an old matched pair take their common direction
parallel to the lifted edge.  For an unmatched point keep the old
direction throughout its configuration.  Comparisons between
unrelated configurations persist by strictness.  Within a group
of one or two configurations all axes now have the same direction.
Rotate them together by a still smaller angle except at the two
endpoints of the lifted edge, if any.  General position again
excludes ties involving these endpoints.  All choices can be made
with polynomial bit length by testing rational determinants.

\smallskip
\begin{prop}\label{p:step}
Let \ts $F\cup H$ \ts be noncrossing, with maximum degree at most two, where
\ts $H$ \ts is an admissible matching disjoint from \ts $F$ \ts as an edge set.
Suppose that all endpoints of \ts $F\cup H$ \ts are interior points of \ts $P$.
We are given the axes for \ts $H$ \ts and for each matching in a given
partition of \ts $F$ \ts into admissible matchings.
Then \. $t(P;F\cup H)$ \. can be computed in polynomial time using an
oracle for counts \ts $t(P';F')$, where \ts $F'$ \ts consists of one lift of each
edge of \ts $F$.  The endpoints of \ts $F'$ \ts are interior, and the algorithm
supplies admissible axes for each matching of the lifted partition.
\end{prop}
\smallskip

In the proof let \. $n=|P|$ \. and \. $b=|H|$\ts.  We can assume \ts $b>0$.
Tilt the axes at the endpoints of each edge of \ts $H$ \ts in opposite
directions by small angles so that each sees its partner above it.
All strict comparisons are unchanged.  Thus an edge of \ts $H$ \ts has
two upper incidences.  Every other possible edge has one upper
and one lower incidence.  This is the only use of the tilt.

\smallskip

\subsection{Prescribing the contacts}
Call an edge of \ts $H$ \ts a \defn{partner edge}, and the two endpoints
\defn{partners}.  The goal is to detect the partner edges while
prescribing a lift of each edge of \ts $F$.
Consider any triangulation \ts $T$ \ts of \ts $P$ \ts containing \ts $F$.  At each vertex,
on each side, list its incident edges in the order in which they
meet the corresponding path, from the first to the last point.
The order of the members of \ts $F$, and the position of a partner
relative to them, are known before \ts $T$ \ts is chosen.
We use the following prescription in every oracle query.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
\item[$\circ$] On the upper side, each incidence in \ts $F$ \ts has a marker at
a junction of consecutive blocks.  In order, these markers divide
the upper path into at most three pieces.  If the vertex has a partner in \ts $H$,
the piece in the angular interval containing the direction to the
partner is called the \defn{long piece}, even if the partner edge
is absent from \ts $T$.
Call the remaining pieces \defn{ordinary}.
\item[$\circ$] On the lower side, assign a single required incidence to the
first point.  If there are two, assign them to the first and last
points, respectively.
\end{itemize}
Lift each edge of \ts $F$ \ts between the two specified markers.  The
resulting edges do not cross.  At a common original vertex
their contact order on either side agrees with the angular order,
and edges leaving on opposite sides are separated there.  At
different vertices the old strict comparisons persist.

The presence of neighbors on a given side is independent of \ts $T$.
Indeed an interior vertex has neighbors on both sides, and at a
hull vertex all rays are in the cone spanned by the hull edges.
Leave vertices with no upper neighbor as singletons.  They have no
requirements and their lower path has fixed length zero.  If the lower side has no neighbors, use the hull
rule below.  No such exceptional vertex has a partner or a marker.

For edges outside \ts $H$ \ts the two path orders agree when projected
onto a common normal to the edge.  Indeed, for an edge from \ts $p$ \ts
to \ts $q$, the determinants of the two directed axes with \ts $q-p$ \ts have
the same sign.  For a partner edge the orders are reversed, which
does not change its unrestricted binomial count.

The marker on an upper path splits the steps assigned to its required
edge into two consecutive parts.  On the lower path the corresponding
marker is an extreme, so on one side of this contact there are no
lower steps.  Requiring the first lower point forces zero lower
steps on all preceding incidences, and requiring the last forces
zero on all following ones.  When both lower markers are prescribed, the interval from the first
required incidence to the second, inclusive, still accepts lower
steps.  With a single marker the interval starts there and ends at
the last incidence.  In particular, if there is a lower neighbor,
at least one incidence accepts lower steps.  The same holds on
each upper piece, counting both parts of a split incidence separately.
For example, a piece between two markers accepts steps at the second
part of the first marked edge and at the first part of the second.
The path in a strip passes through a specified pair of contacts at
most once.  Thus splitting the path there counts each possibility
once, even if one or both subpaths are empty.  In particular, a
strip with its prescribed contact at the first lower vertex, with
\ts $i_1,i_2$ \ts upper steps before and after the contact and \ts $j$ \ts lower
steps in all, contributes \. $\binom{i_2+j}{j}$\ts.  With the last lower
vertex prescribed it contributes \. $\binom{i_1+j}{j}$ \. instead.
Figure~\ref{f:strip} shows the first case with \. $i_1=i_2=2$ \. and \. $j=3$\ts.

\smallskip

\subsection{The local polynomials}
Use the interpolation of Lemma~\ref{l:affine}.  A long piece has
upper and lower polynomials
\[
             (z^m,L^h1) \ts.
\]
For each ordinary piece take the concave sum of three
\emph{reflected} configurations from the same lemma,
with respective profiles
\begin{equation}\label{e:blocks}
  (L^r1,z^{M_i}),\qquad(L^s1,z^{N_i}),\qquad(L^t1,z^{P_i}) \ts,
\end{equation}
where \. $i\in\{1,2,3\}$ \. is the position of the piece at the vertex,
counted from the left and including any long piece.
Thus its upper polynomial is the ordinary product
\. $(L^r1)(L^s1)(L^t1)$\ts.  All pieces at the same vertex are joined by
concave sums.  In particular its lower polynomial is
\begin{equation}\label{e:low}
  V \, = \, L^h Q\quad\hbox{at a matched endpoint},\qquad
  V \, = \, Q\quad\hbox{otherwise} \ts,
\end{equation}
where \ts $Q$ \ts is the \ts $*$-product of the monomials in~\eqref{e:blocks}
present at this vertex, with empty product \ts $1$.
The subscript \ts $i$ \ts ensures that each of the nine exponents
\. $M_i,N_i,P_i$ \. occurs at most once at a vertex.  This will allow us
to vary one exponent while all the other factors in \ts $Q$ \ts stay fixed.  If there is no lower neighbor,
there is one ordinary upper piece and hence three reversed blocks.
The lower hull of their concave sum is a single edge, regardless
of the hulls of the individual blocks.  Thus we extract \. $[z]$ \. on
the combined lower polynomial.  This linear operation commutes
with interpolation.  The resulting scalar \. $[z]Q$ \. is positive
by the product rule.  Divide it out.  In particular we do not have to
continue a hull factor to zero length.

There are at most ten types of blocks.  Each type occurs at most once per vertex.
For each type use one common choice of the moving chord and interpolate in the resulting
variable of Lemma~\ref{l:affine}.  Taking the highest coefficient in
each variable implements the indicated product of formal profiles,
even at the joints.  This costs at most \. $(n+1)^{10}$ \. oracle calls.
The markers stay at the same joints in every query, although
the lengths up to these joints may vary.

\smallskip

\subsection{Order of interpolation}
The long paths detect partner edges.  In~$\S$\ref{s:lower} we then
remove all lower paths, including the lower part of each long block.
Finally the three upper factors in~\eqref{e:blocks} will simulate
the weights in~\eqref{e:geom}.
For the actual point sets take \. $h,r,s,t>n+2$\ts, \ts $m>3h$ \ts and
\ts $M_i>3r$, \ts $N_i>3s$, \ts $P_i>3t$.  We eliminate the parameters in the order
\[
 m,\qquad h,\qquad M_1,N_1,P_1,\ldots,M_3,N_3,P_3,
 \qquad r,s,t\,.
\]
For example, when varying \ts $m$ \ts we may assume that the block
interpolations have already been performed for each value of \ts $m$.
When varying \ts $h$ \ts we use the values obtained after eliminating \ts $m$.
At each step the remaining indices are fixed.  The sample sizes are therefore chosen in reverse order.

\medskip

\section{Extracting the prescribed edges}\label{s:binomial}

\subsection{An interpolation lemma}
Let \. $B_j=\binom{2j}{j}$ \. for \ts $j\ge0$.  We will use the same elementary
lemma three times, with three different sequences.

\smallskip
\begin{lem}\label{l:interp}
Suppose
\begin{equation}\label{e:seq}
    f(j) \ = \ \sum_{i=0}^{l} P_i(j)\,u(j)^i \,,
 \qquad \deg P_i \, \le \,  D \,,
 \qquad u(j)\in\left\{B_j^{-1},\,4^j/B_j,\,2^j\right\} \ts,
\end{equation}
where a single sequence \ts $u$ \ts is used throughout and \. $P_i\in\mathbb Q[j]$\ts.
Given \ts $l,D$ \ts and an integer \ts $j_0\ge0$, one can recover all the \ts $P_i$ \ts
from values of \ts $f$ \ts at integers \ts $j\ge j_0$ \ts polynomially bounded in
\ts $j_0,l,D$.  The cost is polynomial in these parameters and the bit
sizes of the values.
\end{lem}
\smallskip
\begin{proof}
The quotient \. $R(j)=u(j+1)/u(j)$ \. is respectively
\[
       \frac{j+1}{4j+2} \,,\qquad \frac{j+1}{j+1/2} \,,
          \qquad 2 \,.
\]
No positive power of \ts $R$ \ts is \. $A(j+1)/A(j)$ \. for a nonzero rational
function \ts $A$.  For the first and third quotients this follows by
taking the limit at infinity.  For the second, the sum of the orders
of zeros and poles at the integers is zero for \. $A(j+1)/A(j)$ \. and
positive for any positive power of \ts $R$.

The powers of \ts $u$ \ts are therefore linearly independent over rational
functions as sequences on sufficiently large integers.  Otherwise
take a relation with the fewest terms, divide by the term of
smallest exponent, shift by one and subtract.  By minimality,
every remaining coefficient vanishes.  For a nonzero coefficient
\ts $A(j)$ \ts of \ts $u(j)^i$, \ts $i>0$, this gives
\. $R(j)^i=A(j)/A(j+1)$\ts, a contradiction.

Let \. $d=(l+1)(D+1)$\ts.  Evaluate the \ts $d$ \ts functions \. $j^a u(j)^i$\ts,
\. $0\le a\le D$\ts, \. $0\le i\le l$\ts, at \. $x,\ldots,x+d-1$\ts.
Dividing each column by \ts $u(x)^i$ \ts gives a matrix of rational
functions of \ts $x$.  We claim its determinant is not identically zero.
Induct on the number of columns, starting with a single function.
By induction, on the first \ts $d-1$ \ts rows the first \ts $d-1$ \ts columns
are independent for all large \ts $x$.  If the determinant vanished
identically, express the last column of the \emph{original} matrix
as a linear combination of the others on each interval of length \ts $d$.
The overlaps have length \ts $d-1$, so uniqueness forces the coefficients
to be the same on every sufficiently late interval.  This contradicts
linear independence.

Clearing the denominators in each row of the normalized matrix costs
degree at most \ts $ld$, since the quotients are products of shifts of \ts $R$.
The resulting determinant has degree at most \ts $d(D+ld)$.
Testing one more than this many consecutive starting values \ts $x\ge j_0$ \ts
suffices.  Rational linear algebra now proves the claim.
\end{proof}

\smallskip

\subsection{The strip generating function}

Use an indeterminate for each upper piece and each lower path that
can receive steps.  In the strip rule an incidence forbidden to
receive steps is assigned the variable zero.  By Lemma~\ref{l:projection}, the factor for a
strip, or for one part of a split strip, is
\[
 \frac{1}{1-x-y} \, = \, \sum_{i,j\ge0}\binom{i+j}{i}x^i y^j \ts.
\]
Multiplication assigns consecutive portions of the paths in their
prescribed orders.  A polynomial \ts $D$ \ts on a path acts on its
variable \ts $x$ \ts by the finite linear functional
\[
 \langle D,f\rangle \, = \, \sum_{i\ge0} [z^i]D(z)\,[x^i] f(x) \ts.
\]
In particular \ts $z^m$ \ts selects the coefficient of degree \ts $m$.
For a fixed \ts $T$, multiply all strip factors and apply the functionals
in their respective variables.  Finally sum over all \ts $T$ \ts containing
\ts $F$.  This is a description of the oracle answer after interpolation.
We will work with individual summands to prove identities for the sum.

\smallskip

\subsection{A single pair}
Fix the allocations of steps on all paths except the long pieces.
If an edge of \ts $H$ \ts occurs, its two long pieces see one another.
All other incidences of these pieces are with paths of bounded
length for fixed remaining indices.  A neighbor contributing \ts $j$ \ts
steps leaves the factor \. $[y^j](1-x-y)^{-1}=(1-x)^{-j-1}$\ts.
Let \ts $A$ \ts and \ts $B$ \ts be the sums of \ts $j+1$ \ts over the nonpartner
incidences of the respective long pieces.  Their combined contribution is
\begin{equation}\label{e:maincoeff}
 [x^m y^m]\frac{(1-x)^{-A}(1-y)^{-B}}{1-x-y}
 \ = \ \binom{2m+A+B}{m+A} \. + \. R_{A,B}(m)\,,
\end{equation}
where \ts $R_{A,B}$ \ts is a polynomial of degree at most \ts $A+B$.
For \. $A=0$ \. or \. $B=0$ \. this follows by extracting one variable first
and \. $R_{A,B}=0$\ts.  Otherwise use
\. $(1-x)+(1-y)=1+(1-x-y)$ \. to obtain the recurrence for the left
side with terms \. $(A-1,B)$ \. and \. $(A,B-1)$\ts, less
\. $[x^m y^m](1-x)^{-A}(1-y)^{-B}$\ts.  Pascal's rule gives the claim.

If a partner edge is missing, every incidence of either long
piece is opposite a lower path.  Each then gives just \. $[x^m](1-x)^{-A}$\ts,
a polynomial for \ts $m>0$, interpreted as zero for \. $A=0$\ts.
Writing \. $(x)_a=x(x+1)\cdots(x+a-1)$\ts, with \. $(x)_0=1$\ts, we have
\begin{equation}\label{e:central}
 \frac{1}{B_m}\binom{2m+A+B}{m+A}
 \ = \ \frac{(2m+1)_{A+B}}{(m+1)_A(m+1)_B}
 \longrightarrow 2^{A+B} \ts.
\end{equation}

\smallskip

\subsection{Exact recovery}
Let \ts $Z(m)$ \ts be the answer after the block interpolations and the
divisions for the exposed paths.  In the expansion above, a present
partner edge supplies one central binomial factor \ts $B_m$ \ts and a
rational multiplier, or a polynomial remainder.  A missing edge
supplies only a polynomial.  We extract the terms with all \ts $b$ \ts
binomial factors.

For clarity, let \ts $K$ \ts be \ts $10n^2$ \ts plus the sum of the degrees of all
lower polynomials and all upper polynomials on ordinary pieces.
Then \ts $A,B\le K$ \ts for every pair, since each counts incidences and
opposite steps.  Let \. $D(m)=(m+1)_K^{2b}$\ts.  By
\eqref{e:maincoeff} and~\eqref{e:central},
\begin{equation}\label{e:extract}
     D(m) \. \frac{Z(m)}{B_m^b}
          \ = \ \sum_{i=0}^b P_i(m) \. B_m^{-i} \,,
     \qquad \deg P_i \, \le \,  4bK \,.
\end{equation}
Indeed, allocate \. $(m+1)_K^2$ \. to each pair.  The rational multiplier
in~\eqref{e:central} then becomes a polynomial of degree \ts $2K$ \ts with
leading coefficient \ts $2^{A+B}$.  The remainder or the contribution
of a missing pair has degree at most \ts $2K$ \ts before multiplication,
hence at most \ts $4K$ \ts afterwards.  All other weights are independent
of \ts $m$.  Both endpoints of each present partner edge have
their own long piece, and a missing partner edge gives two
independent polynomial factors.

Apply Lemma~\ref{l:interp} to~\eqref{e:extract} and take
\. $[m^{2bK}]P_0(m)$\ts.  Only triangulations containing \ts $F\cup H$ \ts
survive.  On these triangulations the resulting rule is particularly
simple.  Delete the partner strips and substitute \ts $1/2$ \ts for the
variable of each long piece in every other strip.  Indeed, an
opposite allocation of \ts $j$ \ts steps gives \. $(1-1/2)^{-j-1}=2^{j+1}$\ts,
as required by the leading coefficient above.  All other functionals
stay unchanged.  The argument neither enumerates the allocations
nor takes a numerical limit.

\medskip

\section{Removing the lower paths}\label{s:lower}

\subsection{The functionals on the lower side}
After the extraction in~$\S$\ref{s:binomial}, fix the allocations
on the ordinary upper pieces.  Each remaining strip now has at
most one free variable, on its lower side.  Our aim is to set all
these variables to zero.  Every remaining lower variable \ts $y$ \ts
occurs, apart from constant factors, in
\begin{equation}\label{e:ab}
                 (1-y)^{-a}(1-2y)^{-d},
          \qquad a,d \, \ge \, 0,\qquad a+d \, > \, 0\,.
\end{equation}
Indeed, a long incidence gives \ts $2/(1-2y)$ \ts and an ordinary upper
incidence with \ts $j$ \ts steps gives \. $(1-y)^{-1-j}$\ts.  At forbidden lower incidences
we set \. $y=0$ \. in that factor.  There are at most \ts $2n$ \ts incidences at this vertex, counting
both parts of cut strips, and \. $j\le r+s+t$\ts.  Thus \ts $a+d$ \ts is bounded
by \. $J=2n(1+r+s+t)$\ts, independently of the lower lengths.  By partial
fractions the functional in~\eqref{e:ab} on \ts $V$ \ts uses only its
derivatives through order \ts $J$ \ts at \ts $1$ \ts and \ts $2$.  This follows also
from the fact that \. $[y^i](1-cy)^{-q}$ \. is \ts $c^i$ \ts times a polynomial
in \ts $i$ \ts of degree \ts $q-1$ \ts for \ts $q>0$.

\smallskip

\subsection{Eliminating the index \texorpdfstring{$h$}{h}}
Expand \ts $Q$ \ts from~\eqref{e:low} in the basis \ts $L^j1$.
Then \ts $L^hQ$ \ts is a linear
combination of \ts $L^{h+i}1$ \ts for \. $0\le i\le\deg Q$\ts.  With
\. $C(x)=\sum_{j\ge0}C_jx^j=1+xC(x)^2$ \. we have
\[
          \sum_{j\ge0}(L^j1)(z)x^j \, = \, \frac{1}{1-zxC(x)}\,.
\]
To apply~\eqref{e:ab}, sum first over the length of the lower path.
The coefficient of \ts $z^k$ \ts on the right is \. $(xC(x))^k$\ts.
Thus it suffices to substitute \. $y=xC(x)$ \. in~\eqref{e:ab}.
Since \. $1-xC(x)=1/C(x)$ \. and \. $1-2xC(x)=\sqrt{1-4x}$\ts, we obtain
\begin{align}
 [x^j] C(x)^a (1-4x)^{-d/2}
 &\ = \ 2^{-a}\sum_{q=0}^a (-1)^q\binom aq
 4^{j+a}\frac{((d-q)/2)_{j+a}}{(j+a)!}.\label{e:even}
\end{align}
Equality in~\eqref{e:even} follows by expanding
\. $C(x)^a=(1-\sqrt{1-4x})^a/(2x)^a$\ts.
For a term with \. $j=h+i$ \. write \. $v=i+a$ \. and \. $\lambda=(d-q)/2$\ts.
The part depending on \ts $h$ \ts is
\[
        4^{h+v}\,\frac{(\lambda)_{h+v}}{(h+v)!} \,.
\]
If \ts $\lambda$ \ts is a nonpositive integer this vanishes, even at \. $h=0$\ts,
since \. $v>-\lambda$ \. by \ts $q\le a$ \ts and \ts $a+d>0$.
For positive integral \ts $\lambda$ \ts it equals
\. $4^{h+v}(h+v+1)_{\lambda-1}/(\lambda-1)!$\ts.
In the remaining case \. $k=v+\lambda-1/2$ \. is a nonnegative integer,
and the expression is
\[
        B_h \. 4^v(\lambda)_v \.
        \frac{(h+1/2)_k}{(1/2)_k\,(h+1)_v} \,.
\]
This follows by writing \. $(\lambda)_{h+v}=(\lambda)_v(k+1/2)_h$\ts.
In particular there is no pole at any nonnegative integer.

There are exactly \ts $2b$ \ts lower factors involving \ts $h$, since all matched
endpoints are interior.  Let \. $K'=J+\sum\deg Q+2$\ts, summing over
the vertices.  Divide by \ts $B_h^{2b}$ \ts and multiply by
\. $(h+1)_{K'}^{2b}$\ts.  The displayed formulas give~\eqref{e:seq}
with \. $u(h)=4^h/B_h$\ts, \. $l=2b$ \. and \. $D=4bK'$\ts, since each numerator
after clearing its denominator has degree at most \ts $2K'$.
Apply Lemma~\ref{l:interp}, evaluate at \. $h=0$ \. and undo the
known normalization.  This removes all \ts $L^h$ \ts in~\eqref{e:low}.

\smallskip

\subsection{Setting the remaining lower lengths to zero}
Consider one parameter \ts $M$ \ts among the nine in~\eqref{e:blocks}.
At a vertex using \ts $M$, the lower polynomial is \ts $z^M*P$ \ts where
\ts $P$ \ts is independent of \ts $M$.  By expanding \ts $P$ \ts in the same basis,
this is a linear combination of \ts $L^i z^M$, \. $0\le i\le\deg P$\ts.
Use
\[
                (LD)(z) \, = \, \frac{z^2 D(z)-zD(1)}{z-1} \ts.
\]
At \ts $1$ \ts every derivative of \ts $L^i z^M$ \ts through order \ts $J$ \ts is a
polynomial in \ts $M$ \ts of degree at most \ts $J+i$.  At \ts $2$ \ts it is a sum
of such a polynomial and \ts $2^M$ \ts times another such polynomial.
Indeed, at \ts $z=1$ \ts the numerator vanishes, and division by
\ts $z-1$ \ts uses at most one additional derivative there.  At
\ts $z=2$ \ts the denominator is nonzero, and the formula uses only
derivatives at \ts $2$ \ts and the value at \ts $1$.  Induction from
\ts $z^M$ \ts gives the stated degree bounds for all \ts $M\ge0$.
Thus Lemma~\ref{l:interp} with \. $u(M)=2^M$\ts, \. $l=n$ \. and
\. $D=n(J+\max\deg P+1)$ \. permits evaluation at \. $M=0$\ts.
Do this successively for the nine parameters.  The lower polynomials
become \ts $1$, so all remaining lower variables are set to zero.
All degree bounds are uniform in \ts $T$, so the same interpolation
applies to the entire sum.

\medskip

\section{Equalizing the multiplicities}\label{s:equal}

\subsection{A geometric distribution}
Every ordinary upper piece has \ts $d\ge1$ \ts incidences available to
receive steps, counting parts of split strips separately.  We now
have to apply its polynomial
\. $(L^r1)(L^s1)(L^t1)$ \. to \. $(1-x)^{-d}$\ts.  For a polynomial \ts $P$ \ts this
operation uses only derivatives of \ts $P$ \ts at \ts $1$ \ts through order \ts $d-1$.
The generating function of all these values is
\begin{equation}\label{e:mom}
 \sum_{d\ge1}\langle P,(1-x)^{-d}\rangle y^{d-1}
 \ = \ \frac{1}{1-y}\,P\!\left(\frac{1}{1-y}\right) \ts.
\end{equation}
The formula also holds as a Taylor identity for rational functions
regular at \ts $1$, interpreting the left side by derivatives.
Indeed, for \. $P(z)=z^i$ \. the right side is \. $(1-y)^{-i-1}$\ts,
which gives the required binomial coefficients.
For \. $P=L^j1$ \. the value at \ts $d$ \ts is
\[
 [x^j]C(x)^d \, = \, \frac{d}{2j+d}\binom{2j+d}{j} \ts.
\]
This follows by Lagrange inversion or the Catalan recurrence.
After division by \ts $C_j$ \ts it is
\begin{equation}\label{e:rat}
               d\prod_{i=1}^{d-1}\frac{2j+i}{j+1+i} \ts.
\end{equation}
In particular all derivatives needed for the normalized polynomials
are rational functions of \ts $j$, by the triangular change of variables
in~\eqref{e:mom}.

Let \ts $p$ \ts be the number of upper pieces other than the \ts $2b$ \ts long ones.
This excludes unchanged singletons.
Divide by \. $(C_r C_s C_t)^p$ \. and interpolate separately in \ts $r,s,t$.
Since \ts $d\le2n+2$, all the fractions in~\eqref{e:rat} have
a common denominator \. $\prod_{i=1}^{2n+2}(j+1+i)$ \. and their
numerator degrees are at most its degree.  This remains true under
the linear change to derivatives.  In the product each parameter
occurs once per piece, so the \ts $p$-th power of this denominator
suffices for the whole sum.  We can therefore evaluate it at
\[
                      r\to\infty,\qquad s \, = \, -1,\qquad t \, = \, 1 \ts.
\]
These are evaluations of rational functions of the indices.
At infinity we take the ratio of leading coefficients, counting a
missing top coefficient as zero.  At \ts $-1$ \ts none of the denominator
factors vanishes.  The three normalized factors, in Taylor series
about \. $z=1$ \. to every
order used, become respectively
\[
              \frac{z}{(2-z)^2},\qquad
              2z^{-2}-z^{-1},\qquad z\,.
\]
Indeed,~\eqref{e:rat} at infinity gives \ts $d2^{d-1}$, and at \ts $-1$ \ts
it gives \. $1,-2,0,0,\ldots$ \. for \. $d=1,2,3,\ldots$\ts.
Substitute in~\eqref{e:mom} to obtain the displayed functions.
Their product is \ts $1/(2-z)$.  Its coefficients \ts $2^{-i-1}$ \ts are the
probabilities of the geometric distribution on nonnegative integers.
By~\eqref{e:geom} each piece contributes \ts $2^{d-1}$.
Equivalently, substituting \. $P(z)=1/(2-z)$ \. in~\eqref{e:mom}
gives \ts $1/(1-2y)$.  Only the first \ts $d$ \ts Taylor coefficients are needed.

\smallskip

\subsection{Proof of Proposition~\ref{p:step}}
Let \. $e=3n-3-|\partial P|$\ts, where \. $|\partial P|$ \. denotes the number
of hull vertices.  Every triangulation has \ts $e$ \ts edges.
Of these \ts $b$ \ts partner edges have already been removed.  Each other
edge has exactly one upper incidence.  An edge of \ts $F$ \ts has two
such incidences after splitting at the required contact.  Each
incidence on a long piece gives two, and each other piece gives
two per incidence divided by two.  Thus the recovered number is
\[
                   2^{e-b+|F|-p}\,t(P;F\cup H) \ts.
\]
To simplify the exponent, let \ts $u$ \ts be the number of
vertices with an upper neighbor.  We started with \ts $u$ \ts paths,
made \ts $|F|$ \ts cuts and set aside \ts $2b$ \ts long pieces.  Thus
\. $p=u+|F|-2b$ \. and the exponent is \ts $e+b-u$.
All these numbers are known, so division gives the desired count.

For completeness, consider the cost of these operations.
Each interpolation uses polynomially many values at indices
polynomially bounded in the input size and the indices still to be
eliminated.  The number of levels is an absolute constant.  The lower bounds of Lemma~\ref{l:affine}
are compatible with the order of sampling, since \ts $r,s,t$ \ts are
chosen first, the nine exponents next, \ts $h$ \ts next and \ts $m$ \ts last.
The interpolations for the actual point sets are then taken over
the constantly many block types.  The enlarged configurations have
polynomial size, and all query points have polynomial bit length.
An oracle count on \ts $N$ \ts points has at most \. $\binom N2+1$ \. bits.
The Catalan numbers, factorial products and powers in the sampling
matrices have polynomial bit length.  The same holds after solving
each rational linear system, by clearing denominators and bounding
the determinants.  Since the depth is constant, all computations
have polynomial bit cost.
Choosing the configurations sufficiently small preserves the
interiority of the marked points, noncrossing and the admissibility
of all remaining matchings as explained above.\hfill$\square$

\smallskip

\subsection{Proof of Theorem~\ref{th:main}}
Apply Proposition~\ref{p:step} once per class of
Lemma~\ref{l:geometry}.  The resulting oracle calls have no prescribed
edges.  The number of successive reductions is bounded by a constant,
so the composition takes polynomial time.  Multiplying coordinates
by a common positive denominator preserves all orientations and
gives the integer version.  Finally, a witness is the bit vector
of a set of \. $3n-3-|\partial P|$ \. pairwise noncrossing edges.
Such a set is necessarily a triangulation, since every noncrossing
set extends to a triangulation.  The tests take polynomial time and
there is exactly one witness per triangulation.\hfill$\square$

\medskip

\section{Triangulations which may omit interior points}\label{s:all}

\subsection{Outline of the proof of Corollary~\ref{c:all}}
We compute \ts $t(P)$ \ts using an oracle for \ts $t_*$.  First we replace each point
by a small polygon with several prescribed triangles.  Interpolation
in the numbers of vertices on the two sides of the polygon recovers
\ts $t(P)$ \ts from full triangulations containing the prescribed triangles.
We then replace each vertex of each triangle by a long chain, allowing
all interior points to be omitted.  Most of the triangulations now
use all three sides of every triangle after projection.  A calculation
with three independent gamma random variables makes this estimate
precise.

The number of completions of a projected triangulation depends on
its vertex degrees.  Two successive interpolations remove this
dependence.  We explain how to recover exact values from exponentially
accurate estimates in~$\S$\ref{s:two} and apply this procedure
starting in~$\S$\ref{s:removefirst}.

\smallskip

\subsection{Prescribed triangles}\label{s:ovals}
Choose coordinates in which the ordinates of the points of \ts $P$
are distinct.  A rational shear preserves the triangulations and
suffices for this.  We use local axes parallel to these coordinate axes.
For integers \ts $a,b\ge0$, take the following pairs of points in
convex position,
\[
       \bigl(\pm(1-y_j^2),y_j\bigr),\qquad
       y_j=\frac{2j+\mathbf1_{j>0}}{4(a+b+1)},\qquad -b\le j\le a \ts.
\]
The heights have distinct absolute values, so all abscissae
are distinct.  These points lie on two parabolas, one on either
side of the vertical axis.  Each is a vertex of their convex hull,
as can be seen by taking the tangent to its parabola.  There are
no collinear triples: a line through two points on the same side
has absolute slope at least one, whereas the ordinate difference
between opposite sides is less than one and the abscissa difference
is greater than \ts $3/2$.  Call the segment joining a pair a
\defn{rung}.
Add a point just below the interior of each rung, with abscissa
in \ts $(-1/4,1/4)$, and prescribe the three edges of the resulting
triangle.  Choose these abscissae distinct and generic, so that
before lowering the new points only the three points of each rung
are collinear.  This is possible by avoiding the lines through
earlier points, starting with all the endpoints.  Lower the points
by sufficiently small positive amounts.  Use the same configuration
at each point of \ts $P$, flattened as in~$\S$\ref{s:projection}.
Write \ts $Q$ \ts for the resulting set of \ts $N=3n(a+b+1)$ \ts points,
and \ts $E$ \ts for the prescribed edges.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.87cm,line join=round,font=\small]
\coordinate (a) at (-2.8,1.28);
\coordinate (b) at (2.8,1.28);
\coordinate (c) at (-3.45,0);
\coordinate (d) at (3.45,0);
\coordinate (e) at (-3.22,-1.16);
\coordinate (f) at (3.22,-1.16);
\coordinate (g) at (-2.26,-2.28);
\coordinate (h) at (2.26,-2.28);
\coordinate (p) at (-.43,1.07);
\coordinate (q) at (.57,-.19);
\coordinate (r) at (-.12,-1.36);
\coordinate (s) at (.26,-2.5);
\draw[thick] (g)--(e)--(c)--(a) (b)--(d)--(f)--(h);
\foreach \x/\y/\z in {a/b/p,c/d/q,e/f/r,g/h/s}{
 \filldraw[draw=darkblue,fill=darkblue!10,thick] (\x)--(\y)--(\z)--cycle;
 \foreach \w in {\x,\y,\z} \fill (\w) circle[radius=1.45pt];
}
\draw[darkred,dashed] (p)--(c) (p)--(d) (q)--(e) (q)--(f) (r)--(g) (r)--(h);
\end{tikzpicture}
\caption{The configuration for \ts $a=1$, \ts $b=2$.  The four blue
triangles are prescribed.  The dashed edges give one of the three
choices in each intervening pentagon.}\label{f:oval}
\end{figure}

The profile at each original point, with these edges prescribed, is
\begin{equation}\label{e:oval}
                    3^{a+b}\,z^{2a+1} w^{2b+2} \ts.
\end{equation}
Indeed, the top and bottom rungs span the abscissae of all
added points.  Every added point except the lowest lies strictly
between these two segments, so neither path can visit it.
The rung at height zero joins the two extreme abscissae and
separates the upper and lower paths.  All remaining points are
hull vertices, which forces both paths, see Figure~\ref{f:oval}.
Between consecutive triangles is a quadrilateral with a shallow
indentation on its upper edge.  Of the five triangulations of
a convex pentagon, exactly two use the diagonal across this
indentation.  The other three remain, independently in each gap.

Divide \ts $t(Q;E)$ \ts by the product \ts $3^{n(a+b)}$ \ts of the
scalar factors in~\eqref{e:oval}.  For fixed \ts $b$ \ts allocate all lower steps in
Lemma~\ref{l:projection}.  At a vertex with upper neighbors the
factor for the upper path is
\[
      [x^{2a+1}](1-x)^{-D}
               \ = \ \binom{2a+D}{D-1} \ts,
\]
where \ts $D$ \ts is the number of upper neighbors plus the number of
opposite steps.  Thus the answer is polynomial in the upper length
of degree at most \ts $n^2(2b+3)$, including length zero.
An exposed path contributes one for every length.  Interpolate to
zero from odd positive lengths.  The same argument for the lower
length, now of degree at most \ts $n^2$, permits interpolation from
positive even lengths to zero.  At two zero lengths each triangulation
of \ts $P$ \ts contributes one.  Choose the samples for the second
interpolation first.

\smallskip

\subsection{The second replacement}
Call the points of \ts $Q$ \ts \emph{sites}.  At each of the three sites of
a prescribed triangle take the tangent to the upward parabola
through the three sites as local horizontal axis, directed to the
right.  The other two sites are strictly above this axis.  By taking the indentations sufficiently shallow we ensure that comparisons
between different rungs of the same replacement are determined
by their heights.  Indeed, the tangent slopes tend to zero as
the added points approach the rungs.  After flattening, comparisons
between different original centers are determined by their distinct
ordinates.  Thus every prescribed edge has two upper incidences.  Every other edge
has one upper and one lower incidence.  Call the latter edges
\emph{ordinary}.  Only the three sites of the lowest rung in the entire set \ts $Q$
have an exposed lower side.  There is no exposed upper side.

Let \ts $k,m\ge1$.  Make the following replacements, flattening
again in the indicated axes.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item[$\circ$] At an interior site take a strictly concave chain
of \ts $k$ \ts points followed by a strictly convex chain of \ts $m$ \ts points.
Arrange the blocks as a concave sum with a single intervening
edge.  Thus the blocks are disjoint.  The slopes within the first
block exceed all slopes between blocks, which in turn exceed the
slopes within the second.
\item[$\circ$] At each hull site take just a strictly concave chain
of \ts $k+1$ \ts points.
\end{itemize}
Write \ts $Q_{k,m}$ \ts for this set.  At the three lowest sites the
two endpoints are hull vertices, since the lower hull of a concave
chain is one edge.  At every other hull site exactly one endpoint
is a hull vertex.  Indeed, the local horizontal line at such a
site intersects the interior of the cone spanned by the two hull
edges in precisely one ray.  Both supporting bridges use the
extreme point on the opposite ray, by the secant comparison in
Lemma~\ref{l:projection}.
These are all the required points for \ts $t_*(Q_{k,m})$.

Group the choices by the sites with at least one selected point.
All hull sites occur.  If there is a site on one side of an axis, maximizing the
corresponding signed linear functional shows that some hull
site lies strictly on that side.  Since every hull site occurs,
the exposed sides remain the same.  Apply Lemma~\ref{l:projection}
to the selected subsets at the occupied sites.  The horizontal and
secant comparisons hold for all subsets at once.  The construction
uses a bounded number of flattenings and strict rational inequalities,
so the coordinate argument at the end of~$\S$\ref{s:affine} applies.
In particular no query has three collinear points.

\smallskip

\subsection{Three strips}
Fix the local objects and the allocations on the ordinary edges.
If all three edges of a prescribed triangle occur and the remaining
upper lengths are \ts $i,j,l$, their contribution is
\[
 K(i,j,l) \,=\, [x^i y^j z^l]\,
 \frac{1}{(1-x-y)(1-y-z)(1-z-x)} \ts.
\]
We have the useful identity
\begin{equation}\label{e:gamma}
 K(i,j,l) \,=\, 4\cdot 2^{i+j+l}
   \Pr\bigl\{X,Y,Z\ \text{ satisfy the triangle inequalities}\bigr\},
\end{equation}
where the variables are independent, with respective densities
\ts $e^{-u}u^r/r!$ \ts on \ts $u>0$, for \ts $r=i,j,l$.
Indeed, write the first factor as
\. $\int_0^\infty e^{-s(1-x-y)}\,ds$ \. and similarly use \ts $t,v$ \ts
in the other factors.  Change variables to
\. $(s+v)/2$, \ts $(s+t)/2$, \ts $(t+v)/2$\ts.
The image of the positive octant is the triangle cone and the
inverse Jacobian has absolute value four.  Taking coefficients
gives~\eqref{e:gamma}.

Suppose \ts $.65k\le i,j,l\le .95k$.  The probability in~\eqref{e:gamma}
is at least \ts $1-3e^{-k/50}$.  Indeed, Markov's inequality
applied to \ts $\exp((X-Y-Z)/10)$ \ts gives
\[
 \Pr\{X\ge Y+Z\}\ \le\ (.9)^{-i-1}(1.1)^{-j-l-2}
                  \ \le\ e^{-k/50} \ts.
\]
The other two inequalities follow by symmetry.  If the edge with variables
\ts $x,y$ \ts is missing, the coefficient is at most
\[
 [x^i y^j z^l]\frac{1}{(1-y-z)(1-z-x)}
         \ = \ \binom{i+j+l+1}{l} \ts.
\]
The last expression is at most \ts $2^{i+j+l+1}e^{-k/100}$
by the binomial tail bound: writing \ts $s=i+j+l+1$, we have
\ts $s/2-l\ge .175k+1/2$ \ts and \ts $s\le2.85k+1$.  Without restrictions on the lengths,
\ts $4\cdot2^{i+j+l}$ \ts is always an upper bound.  For an absent site
we may use length zero and delete its incident factors.

\smallskip

\subsection{The resulting weights}\label{s:weights}
We first describe the sum obtained by retaining only triangulations
\ts $T$ \ts of \ts $Q$ \ts containing \ts $E$, replacing each \ts $K$ \ts by
\ts $4\cdot 2^{i+j+l}$, and allowing unrestricted ordinary upper
allocations.  More precisely, if the upper length at a site is
\ts $A$ \ts and ordinary edges take \ts $u$ \ts steps there, the remaining
length supplies \ts $2^{A-u}$.  Extend this weight to \ts $u>A$ \ts as
well.  Summing over the steps given to one ordinary edge now gives
\[
                \frac{1}{1-1/2-y} \ = \ \frac{2}{1-2y} \ts.
\]
Thus each ordinary edge gives two and each site with \ts $d$ \ts lower
neighbors applies its lower polynomial to \ts $(1-2y)^{-d}$.
The upper and lower lengths still come from the \emph{same} local
object.  For example, the contribution of a concave chain with
\ts $j+1$ \ts selected points, apart from the edge factors, is
\begin{equation}\label{e:hchain}
    2^j\langle L^j1,(1-2y)^{-d}\rangle
       \ = \ 2^j [x^j](1-4x)^{-d/2}
       \ = \ 8^j\frac{(d/2)_j}{j!} \ts,
\end{equation}
by~$\S$\ref{s:lower}.  We always have \ts $d\ge1$ \ts except at
the three lowest sites.  Each of these contributes instead
\[
 D_k \ = \ \sum_{j=1}^k \binom{k-1}{j-1} 2^j C_{j-1} \ts,
\]
since both endpoints are required and the lower hull has length one.
The bound \ts $\binom{2j}j\ge4^j/(2j+1)$ \ts gives
\ts $D_k\ge 9^k/(10(k+1)^2)$\ts.

At each remaining site \ts $p$ \ts with \ts $d$ \ts lower neighbors,
write \ts $W_{p,d}(k,m)$ \ts for the sum of the local weights over
allowed nonempty subsets.  Write
\ts $o=3N-3-|\partial Q|-N$ \ts for the number of ordinary edges of
\ts $T$.  We claim that
\begin{align}
 \frac{t_*(Q_{k,m})}{4^{N/3}\,2^o\, D_k^3\,9^{k(N-3)}}
    &\,=\, \sum_{T\supseteq E}\
       \prod_{p}\frac{W_{p,d_p}(k,m)}{9^k} \ + \ \mathcal E \ts,
                 \label{e:approx}\\
 |\mathcal E| &\,\le\, 2^{O(N^2(m+1))}(k+1)^6 \exp(-c k/N) \ts,
                 \nonumber
\end{align}
for \ts $k\ge100(m+1)$, with \ts $c>0$ \ts absolute.  The sum is over
full triangulations of \ts $Q$, the product omits the three lowest
sites, and \ts $d_p$ \ts is the number of lower neighbors of \ts $p$ \ts in~$T$.

\smallskip

\nin\emph{Proof of the estimate.}
For every projected triangulation on an occupied subset of sites,
form a positive majorant as follows.  Use the bound
\ts $4\cdot 2^{i+j+l}$ \ts for every prescribed triangle, whether or
not its edges occur, with zero length at a site that is absent.
For each occupied site this supplies the weight \ts $2^A$
and the discount \ts $2^{-u}$ \ts for its ordinary upper steps.
Allow unrestricted ordinary upper allocations.  This majorizes
the actual count and, when all sites and prescribed edges
occur, gives exactly the extended sum defining the right hand
side of~\eqref{e:approx}.  We bound two exceptional sets of
terms in the majorant before estimating the relative error on
the other terms.

First, mark each ordinary upper step by \ts $1+\delta$, where
\ts $\delta=1/(200N)$.  The new strip factor is \ts $q/(1-qy)$,
with \ts $q=2/(1-\delta)$.  For a lower polynomial \ts $L^j1$ \ts the
marked weight, including the incoming edge factors, is at most
\[
 q^d[x^j](1-qxC(x))^{-d}
 \ \le \ (2/\delta)^d\,4^j(1-4\delta^2)^{-j} \ts.
\]
Indeed, evaluate the series with nonnegative coefficients at
\ts $x=(1-4\delta^2)/4$.  The same bound without the first factor
holds for a lower hull coefficient.

To include the second block, suppose the first has \ts $s\ge1$ \ts
selected points and the second has \ts $r\ge1$.  By the joining rule
in~$\S$\ref{s:projection} their profile is
\[
          \bigl(z^s(L^{r-1}1)(z),\ L^s w^{r-1}\bigr) \ts,
\]
where \ts $L$ \ts on the right acts in \ts $w$.  Its upper value at
\ts $2$ \ts is at most \ts $2^s4^{r-1}$, and its lower polynomial is
bounded coefficientwise by \ts $L^{s+r-1}1$.  A single nonempty
block satisfies the same bounds with the absent block omitted.
For a fixed selection of \ts $s$ \ts points, including \ts $s=0$,
each point of the second block, if selected, costs at most
\ts $16/(1-4\delta^2)<17$ \ts in this bound.  Summation over that
block thus costs at most \ts $18^m$ \ts in addition to
\ts $8^s(1-4\delta^2)^{-s}$ \ts and the factor \ts $(2/\delta)^d$.
At a hull site \ts $s$ \ts counts the selected points among the \ts $k$
points other than one required endpoint.  Requiring a second
endpoint only reduces this bound.

Summing \ts $\binom ks8^s$ \ts gives \ts $9^k$.  Thus the terms with at
least \ts $k/10$ \ts ordinary upper steps in total acquire the saving
\[
 (1+\delta)^{-k/10}(1-4\delta^2)^{-Nk}
                 \ \le \ \exp(-k/(5000N)) \ts.
\]
Second, with \ts $q=2$ \ts and the same test value of \ts $x$,
dominate the weights for the first block by
\ts $\binom ks8^s(1-4\delta^2)^{-s}$, times the site factors
independent of \ts $s$ \ts from the preceding bound.
The normalized weights \ts $\binom ks8^s/9^k$ \ts form a binomial
distribution with mean \ts $8k/9$.  The binomial mass outside
\ts $[.80k,.93k]$ \ts is at most \ts $2\exp(-.0032k)$ \ts by the
standard bound for deviations of at least \ts $.04k$.  This
includes omitted sites.  Even the product of the extra factors
is at most \ts $\exp(.00011k/N)$\ts.

Outside these events every site occurs.  Its upper length lies
between \ts $s-1$ \ts and \ts $s+m$, and at most \ts $k/10$
steps are used on ordinary edges altogether.  Since
\ts $k\ge100(m+1)$, the remaining lengths belong to
\ts $[.65k,.95k]$.  If all prescribed edges occur, the relative
error in replacing the product of the triangle coefficients
by its majorant is at most \ts $N e^{-k/50}$ \ts by~\eqref{e:gamma}.
If an edge is missing, at least one triangle coefficient yields
the factor \ts $e^{-k/100}$ \ts relative to the majorant.  There are at most \ts $2^{N+\binom N2}$ \ts projected graphs
with their occupied sets, and \ts $\sum d\le 3N$.  These factors, the choices of exceptional sites and the lower
bound on \ts $D_k$ \ts prove~\eqref{e:approx}: after dividing by
\ts $9^{kN}$, the product of the site factors is bounded by
\ts $18^{mN}(400N)^{3N}$, apart from the exponentially small
bounds just obtained.  The factor \ts $4^{N/3}$ \ts for the triangle majorants cancels
with that in~\eqref{e:approx}, and \ts $2^o\ge1$.  Replacing
\ts $9^{kN}$ \ts by \ts $D_k^3 9^{k(N-3)}$ \ts costs at most
\ts $10^3(k+1)^6$ \ts in this estimate.
In particular one may take \ts $2^{100N^2(m+1)}$ \ts for the
first factor in the error bound and \ts $c=10^{-6}$.\hfill$\square$

\smallskip

\subsection{An interpolation with two sequences}\label{s:two}
For \ts $d\ge1$ \ts and \ts $k\ge0$ \ts define
\begin{align}
 H_d(k)&\,=\,\sum_{j=0}^{k-1}\binom{k}{j+1}8^j
                        \frac{(d/2)_j}{j!} \ts,
         &\sum_{k\ge0} H_d(k)t^k
          &\,=\,\frac{t(1-t)^{d/2-2}}{(1-9t)^{d/2}}\ts.
                       \label{e:H}
\end{align}
The sum is the weight in~\eqref{e:hchain} for a nonempty subset
of a concave chain of \ts $k$ \ts points.  Write
\[
 U(k)=9^{-k}H_1(k),\qquad V(k)=9^{-k}H_3(k) \ts.
\]
We will need the following quantitative form of interpolation.

\smallskip
\begin{lem}\label{l:stable}
Given positive integers \ts $A,B,D,k_0$, let
\ts $F\in\mathbb Q[x,X,Y]$ \ts have degree at most \ts $D$ \ts
and coefficients with numerators and denominators of at most
\ts $B$ \ts bits.  Suppose that for integers \ts $k\ge k_0$ \ts we can compute
rational approximations to \ts $F(k,U(k),V(k))$ \ts with error at most
\[
               2^A(k+1)^A \exp(-k/A) \ts.
\]
Then we can recover \ts $F$ \ts exactly, using sample indices and a
number of bit operations polynomial in \ts $A,B,D,k_0$ \ts and the
bit sizes of the samples.
\end{lem}
\smallskip
\begin{proof}
Write \ts $P_j=[t^j]\bigl((1-t)(1-9t)\bigr)^{-1/2}$.  From~\eqref{e:H},
\[
 H_1(j+1)=H_1(j)+P_j,\qquad H_3(j+1)=9H_3(j)+P_j,
 \qquad 2jP_j=H_1(j)+9H_3(j) \ts.
\]
The last equality follows by differentiation.  For \ts $j>0$ \ts
the column \ts $(U,V)^{\mathsf t}$ \ts therefore advances by the matrix
\[
 M(j)\ =\ \frac19\left[
     \begin{pmatrix}1&0\\0&9\end{pmatrix}
        +\frac1{2j}\begin{pmatrix}1&9\\1&9\end{pmatrix}\right] \ts.
\]
Let \ts $\sigma$ \ts act on \ts $\mathbb C(x,X,Y)$ \ts by replacing \ts $x$ \ts by
\ts $x+1$ \ts and the column \ts $(X,Y)^{\mathsf t}$ \ts by
\ts $M(x)(X,Y)^{\mathsf t}$.  This is a field automorphism.

\smallskip
\nin\emph{No finite invariant set of directions.}
We show that no homogeneous form of positive degree in \ts $X,Y$,
with coefficients in \ts $\mathbb C(x)$, is carried to a scalar
multiple of itself by \ts $\sigma$.  Its projective zeros would be a
nonempty finite family of algebraic functions permuted by the shift
and the projective map of \ts $M$.  In the projective coordinate
\ts $R=(X+9Y)/(X+Y)$, the map is
\begin{equation}\label{e:riccati}
          R(x+1)\ =\ \frac{5(2x+1)-9x/R(x)}{x+1} \ts.
\end{equation}
This follows by substituting \ts $M(x)(X,Y)^{\mathsf t}$
in the ratio.  For a family of directions, the two sides
of~\eqref{e:riccati} may refer to different members of the family.

The set of branch points of the family in the complex plane
is finite and invariant under translation by one, since
the fractional linear map and its inverse are rational over
\ts $\mathbb C(x)$ \ts and thus preserve the fields generated by the
branches.  Hence there are no finite branch points.
Each branch is rational.  Indeed it is single valued and meromorphic
on the simply connected plane, and algebraicity gives polynomial
growth at infinity.  We would therefore have a finite cycle of
rational functions, with~\eqref{e:riccati} taking one member to the next.
Fix one such cycle.

At infinity the map tends to \ts $R\mapsto10-9/R$, whose only periodic
points are its fixed points \ts $\lambda=1,9$ \ts (conjugate the map
to a dilation).  Thus all members have the same limit \ts $\lambda$.
They coincide.  Otherwise, subtract the equations
\eqref{e:riccati} for two consecutive members of the cycle.
The first nonzero coefficient of their difference in powers of
\ts $1/x$ \ts is multiplied by \ts $9/\lambda^2$ \ts at each step
(the shift does not change this first coefficient).  As this
multiplier is either nine or one ninth, returning to the same
pair of members is impossible.  For a single rational solution, compare coefficients of \ts $1/x$
in~\eqref{e:riccati} to obtain
\[
                  R(x)=\lambda\bigl(1-1/(2x)+O(x^{-2})\bigr) \ts.
\]
But at any nonintegral point \ts $a$ \ts the coefficients
\ts $x$ \ts and \ts $x+1$ \ts in~\eqref{e:riccati} are nonzero.
A zero at \ts $a$ \ts is therefore paired with a pole of equal
order at \ts $a+1$, and every nonintegral pole arises in this way.
Factoring the numerator and denominator of \ts $R/\lambda$
shows that its coefficient of \ts $1/x$ \ts is the sum of its
poles minus the sum of its zeros, with multiplicities.
Each nonintegral pair contributes an integer, as do all integral
zeros and poles.  This contradicts the coefficient \ts $-1/2$.

\smallskip
\nin\emph{A nonzero determinant.}
The only elements fixed by \ts $\sigma$ \ts are constants.  Indeed, in
a reduced invariant fraction over \ts $\mathbb C(x)$, the numerator
and denominator are each carried to scalar multiples of themselves.
Their highest homogeneous parts have this property as well, so both
degrees are zero.  A periodic rational function of \ts $x$ \ts is constant.

List the \ts $h=\binom{D+3}3$ \ts monomials of degree at most \ts $D$
as \ts $f_1,\ldots,f_h$.  We have
\[
              \Delta=\det\bigl(\sigma^i f_j\bigr)_
                         {0\le i<h,\,1\le j\le h}\ne0 \ts.
\]
For completeness, in any field with automorphism the determinant
vanishes only for dependence over the fixed field.  Divide row
\ts $i$ \ts by \ts $\sigma^i f_1$, then subtract consecutive rows, starting
at the bottom.  Induction gives dependence of the differences
\ts $\sigma(f_j/f_1)-f_j/f_1$ \ts over the fixed field.  The corresponding
combination of the quotients is fixed, proving the assertion.

\smallskip
\nin\emph{Size of the determinant.}
Each column has a fixed degree in \ts $X,Y$, so \ts $\Delta$ \ts
is homogeneous of some degree \ts $S\le hD$ \ts in these variables.
The forms \ts $\Delta,\sigma\Delta,\ldots,\sigma^S\Delta$
have no common projective zero over the algebraic closure of
\ts $\mathbb C(x)$.  Otherwise the successive greatest common divisors
would at some step retain the same positive degree.  Indeed, for
\ts $G_i=\gcd(\Delta,\ldots,\sigma^i\Delta)$ \ts we have
\ts $G_{i+1}=\gcd(G_i,\sigma G_i)$ \ts up to scalars.  Equality of
positive degrees forces \ts $\sigma G_i$ \ts to be a scalar multiple
of \ts $G_i$, a contradiction.

The forms have rational coefficients.  Set \ts $Y=1$ \ts and
use the Euclidean algorithm to express one as a polynomial
combination of the resulting polynomials in \ts $\mathbb Q(x)[X]$.
The degrees in \ts $X$ \ts of the multipliers can be bounded by
\ts $(S+1)^2$, by taking one gcd at a time.
These degree bounds also give a linear system over \ts $\mathbb Q(x)$
for the multipliers, with polynomially many unknowns and equations.  All degrees
in \ts $x$ \ts and all coefficient bit lengths are polynomial in \ts $D+1$.
Indeed the matrices for the first \ts $h+S$ \ts shifts use products
of linear denominators.  Clear these in each row and expand the
determinant.  The resulting degrees and bit lengths are polynomial,
since the logarithm of the number of terms is polynomial.  The
same bounds follow by minors for the linear system giving the
polynomial combination.

Specialize at a large positive integer \ts $k$ \ts away from the poles
of this identity.  There are only polynomially many excluded
integers.  Both sequences have absolute value at most \ts $k+1$,
by~\eqref{e:H}, and \ts $V(k)\ge1/9$ \ts for \ts $k\ge1$ \ts by the
recurrence.  Evaluate the identity at \ts $X=U(k)/V(k)$ \ts and restore
the factor \ts $V(k)^S$.  By the shift recurrence,
\ts $(\sigma^i\Delta)(k,U(k),V(k))$ \ts is the determinant of the
matrix evaluating the monomials at the \ts $h$ \ts consecutive indices
starting at \ts $k+i$.  At least one such determinant for \ts $0\le i\le S$
has absolute value at least
\[
                         2^{-p(D+1)\log_2(k+2)}
\]
for some polynomial \ts $p$.  Indeed, the values of the multipliers at \ts $X=U(k)/V(k)$
are bounded by \ts $2^{p_0(D+1)\log_2(k+2)}$ \ts for some
polynomial \ts $p_0$.  After clearing denominators the coefficients
have polynomial degree and bit length, and a nonzero integer
denominator has absolute value at least one.  Also
\ts $|U(k)/V(k)|\le9(k+1)$.  The combination equals one,
so at least one dehomogenized determinant is at least the
reciprocal of the sum of these bounds in absolute value.
Restoring \ts $V(k)^S\ge9^{-S}$ \ts gives the claimed bound.  The same estimate
with a larger polynomial bounds the entries of the inverse from
above by \ts $2^{p(D+1)\log_2(k+2)}$, by Cramer's rule.

The sample matrices are known exactly.  Try successive starting
indices from \ts $k_0$, skipping singular matrices.  Stop when
the maximum absolute row sum of the inverse times the maximum
of the error bounds over the sample block is less than \ts $2^{-2B-2}$.
Use the rational upper bound \ts $2^{-\lfloor k/A\rfloor}$ \ts in
place of the exponential.  The polynomial estimates above
guarantee that a polynomially bounded index suffices, since the
error decreases exponentially whereas the inverse norm grows
at most polynomially in \ts $k$ \ts with exponent polynomial
in \ts $D$, on a nonsingular block among at most polynomially
many successive blocks.
Solve the linear system and recover each rational coefficient
by continued fractions.  Distinct rationals with denominators at
most \ts $2^B$ \ts differ by at least \ts $2^{-2B}$.
All matrix entries have polynomial bit length by~\eqref{e:H}.
\end{proof}

\smallskip

\subsection{Removing the first chain}\label{s:removefirst}
Logarithmic differentiation of~\eqref{e:H}, with \ts $\alpha=d/2$,
gives, for \ts $d\ge3$,
\begin{equation}\label{e:Hrec}
 9\alpha H_{d+2}(k)
   \ = \ (8k+10\alpha-10)H_d(k)+(2-\alpha)H_{d-2}(k) \ts.
\end{equation}
In particular every odd index gives a polynomial combination of
\ts $H_1,H_3$.  For the even indices we have
\[
 H_2(k)=(9^k-1)/8,\qquad H_4(k)=k9^{k-1} \ts.
\]
Since the coefficient of \ts $H_2$ \ts vanishes in the recurrence
for \ts $H_6$, every even index at least four gives \ts $9^k$ \ts
times a polynomial.  Write
\[
        \widehat H_d(k)=H_d(k)+\tfrac18\,\mathbf1_{d=2} \ts.
\]
Thus \ts $9^{-k}\widehat H_d(k)$ \ts is a polynomial in
\ts $k,U(k),V(k)$ \ts for every \ts $d\ge1$.

At a hull site other than the three lowest, subtract the subsets
omitting the required endpoint.  The weight is
\[
        H_d(k+1)-H_d(k)=\widehat H_d(k+1)-\widehat H_d(k) \ts.
\]
To calculate the weight at an interior site, write \ts $S(z,w)$
for the sum of the profiles of the nonempty subsets of a block.
Expand it in the basis \ts $z^i(L^j1)(w)$, and denote by \ts $\overline S(z,v)$
the polynomial obtained by replacing \ts $(L^j1)(w)$ \ts by \ts $v^j$.
For two blocks separated as in the second replacement, the polynomial
\[
                         1+zv\,\overline S(z,v)
\]
is multiplicative under juxtaposition.  Indeed, when both subsets
are nonempty their joining edge contributes \ts $zv$ \ts by the
concave sum rule.  The two single-block terms account for all
other nonempty subsets.

Set \ts $z=2$ \ts as required by~$\S$\ref{s:weights}.  For the first
block the polynomial is \ts $(1+2v)^k$.  Write the polynomial of
the second block as
\[
              R_m(v)=\sum_{j=0}^m c_j(1+2v)^j,\qquad
                 \sum_j c_j=R_m(0)=1 \ts.
\]
The coefficients can be computed from the reflected chain profiles
by triangular elimination.  Since \ts $\sum_j c_j=1$, the polynomial for
nonempty subsets is
\[
 \frac{(1+2v)^k R_m(v)-1}{2v}
       \ =\ \sum_{j=0}^m c_j\,\frac{(1+2v)^{k+j}-1}{2v} \ts.
\]
Each summand now uses a single concave chain.  Applying the lower
functional gives
\[
                  W_{p,d}(k,m)=\sum_{j=0}^m c_j H_d(k+j) \ts.
\]
Replacing \ts $H$ \ts by \ts $\widehat H$ \ts therefore adds precisely
\ts $\mathbf1_{d=2}/8$ \ts at an interior site.  The normalized error
is exponentially small in \ts $k$.

For clarity, use \ts $U(k+1),V(k+1)$ \ts as the two variables when
applying Lemma~\ref{l:stable}, shifting the sample index by one.
The forward shifts now have denominators among \ts $k+1,\ldots,k+m$.
For the single backward step,
\[
   M(k)^{-1}
      \ =\ 9\begin{pmatrix}1&0\\0&1/9\end{pmatrix}
       \left(I-\frac{1}{2(k+1)}
            \begin{pmatrix}1&1\\1&1\end{pmatrix}\right)
\]
is regular at zero.  It takes \ts $(1/9,1/9)^{\mathsf t}$ \ts to zero
there.  After replacing each \ts $H$ \ts by \ts $\widehat H$,
write the normalized local factors on the right hand side
of~\eqref{e:approx} as rational functions of
\ts $k,U(k+1),V(k+1)$.  Multiplying their sum of products by
\ts $((k+1)_m)^N$ \ts clears all denominators that depend on \ts $k$.
By~\eqref{e:approx}, the identically normalized oracle value
approximates this polynomial, with an exponentially small
error times a polynomial in \ts $k$.
Lemma~\ref{l:stable} recovers the resulting polynomial.  Evaluate
at \ts $k=0$, \ts $U(1)=V(1)=1/9$ \ts and divide out the clearing
factor.  All shifted values are then their actual values at the
indicated indices.  The hull weights become one.  The first chain
has disappeared, leaving the sum
\begin{equation}\label{e:cup}
                  \sum_{T\supseteq E}
                    \prod_{p\ \mathrm{interior}}
                    \bigl(J_{d_p}(m)+\tfrac18\mathbf1_{d_p=2}\bigr) \ts,
\end{equation}
where \ts $J_d(m)$ \ts is the weight for the second block alone.

\smallskip

\subsection{Removing the second chain}
For \ts $j+1$ \ts points on a convex chain the upper polynomial is
\ts $L^j1$ \ts and the lower one is \ts $w^j$.  At \ts $2$ \ts the first
has value \ts $\binom{2j}j$, by the generating function in
$\S$\ref{s:lower}.  Consequently
\[
 J_d(m)\ =\ \sum_{j=0}^{m-1}\binom{m}{j+1} 8^j
            \frac{(1/2)_j}{j!}\binom{j+d-1}{d-1} \ts.
\]
The last binomial coefficient is a polynomial of degree \ts $d-1$
in \ts $j$.  Expand it in the basis
\[
       \frac{(i+1/2)_j}{(1/2)_j}
          \ = \ \frac{(j+1/2)_i}{(1/2)_i},\qquad 0\le i<d \ts.
\]
Thus \ts $J_d(m)$ \ts is a linear combination of the \emph{odd}
terms \ts $H_{2i+1}(m)$ \ts alone.  This explains the opposite
curvatures of our two chains.

Divide~\eqref{e:cup} by \ts $9^{mI}$, where \ts $I$ \ts is the number
of interior sites.  Terms using at least one correction are now
exponentially small in \ts $m$.  Apply Lemma~\ref{l:stable} once
more to recover the polynomial obtained by omitting all corrections.
Evaluate at \ts $m=1$, \ts $U(1)=V(1)=1/9$ \ts and restore the factor
\ts $9^I$.  Since \ts $J_d(1)=1$ \ts for every \ts $d$, we obtain
exactly \ts $t(Q;E)$.

\smallskip

\subsection{Cost and conclusion}
We detail the size bounds for the two recoveries.  In the first,
the degrees \ts $d$ \ts are at most \ts $N$ \ts and there are at most
\ts $m$ \ts forward shifts.  In the second, the indices in~\eqref{e:Hrec}
are at most \ts $2N+1$.  All bases used above are triangular with
rational entries of polynomial bit length.  The recurrence introduces
only linear factors in the index variable and integer divisors at
most \ts $20(N+1)$.  It follows that the degrees and coefficient
bit lengths after clearing denominators are polynomial in \ts $N+m$
in the first recovery and in \ts $N$ \ts in the second.

More explicitly, form the list of local polynomials for
all \ts $d$ \ts and both types of site.  Take the product of the
denominators of all their coefficients as a common denominator.
Its \ts $N$-th power suffices for the sum.  Degrees add, and if
\ts $B_0$ \ts bounds the sum of absolute coefficients of every local
polynomial, the corresponding sum for the answer is at most
\ts $2^{N^2}\max(1,B_0)^N$.  Both this bound and the common denominator
have polynomial bit length.  This gives computable bounds without
listing any triangulations.  For evaluation at \ts $l=k$ \ts or \ts $l=m$,
respectively, replace \ts $B_0$ \ts by \ts $B_0(l+2)^D$ \ts for local degree
bound \ts $D$.  Before clearing denominators the discarded terms
have at least one factor \ts $9^{-l}/8$ \ts and at most \ts $2^N$ \ts
choices of corrected sites.  The argument
of~\eqref{e:approx} gives, for example, the bound there with
\ts $2^{100N^2(m+1)}$ \ts and \ts $c=10^{-6}$.  Multiplication by
\ts $((k+1)_m)^N$ \ts costs at most \ts $(k+m)^{mN}$.  These estimates
give the error bound in Lemma~\ref{l:stable} with polynomially
bounded \ts $A$ \ts in both applications.

Choose the samples in \ts $m$ \ts first, then those in \ts $k$ \ts for
each fixed \ts $m$.  All query sizes and bit costs are polynomial.
Together with~$\S$\ref{s:ovals} this gives the reduction from
Theorem~\ref{th:main}.  Multiplying by common denominators gives
integer coordinates.  Finally, guess the subset of interior points
and use the edge witness in~$\S$\ref{s:equal} on that subset together
with the hull vertices.  The vertex set is uniquely determined by
the triangulation.  This proves membership in \ts $\shp$ \ts and
completes the proof of Corollary~\ref{c:all}.\hfill$\square$


\textcolor{blue}{
\subsection*{AI disclaimer}
Except for this disclaimer and minor edits to improve readability,
this paper is fully written by ChatGPT-6 Pro in response to a series 
of well chosen prompts.  The author made no mathematical contribution 
to the paper, made no effort to check the validity of the results, 
and takes no credit for obtaining them.  We do, however, take pride in human
ingenuity which allowed our civilization to obtain this result, 
even if it's AI assisted, as we did not expect to live long enough
to see this proved.  
}

\end{document}